\documentclass[11pt]{article}
\usepackage{project42}
\hypersetup{pdftitle={From Lean to Lemmas: A Human-Readable Reconstruction of Alpöge's Proof
of GRH for Dirichlet L-Functions}, pdfauthor={Tomislav R. Matijasevic},
  pdfsubject={Project 42, version 42.2, first edition for open review}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries From Lean to Lemmas: A Human-Readable Reconstruction of Alpöge's Proof
of GRH for Dirichlet L-Functions\par}
\vspace{1.1em}
{\large Dec 23, 2026 · Tomislav R. Matijasevic\par}
\vspace{0.6em}
{\emph{Project 42: The Ultimate Question of Primes, Zeta, and
Everything.}\par}
\vspace{0.4em}
{Version 42.2 · 23 December 2026 · First edition • Open for expert review\par}
\vspace{0.4em}
\end{center}
\vspace{0.6em}

\hypertarget{purpose-of-this-work}{%
\section{Purpose of this work}\label{purpose-of-this-work}}

A machine may verify a mathematical proof of extraordinary complexity. Making that proof intelligible to the human mind is another undertaking entirely. It is understanding that allows mathematics to be questioned, taught and carried beyond the limits of its original discovery. Such understanding requires a coherent conceptual representation of the argument in the familiar language of classical mathematical notation, calculation and proof.

This reconstruction seeks to bring Alpöge's formally verified argument into that language. A reader can now follow its principal ideas from the distribution of primes through theta lifts, determinant inequalities and Galois representations without having to interpret the vast body of underlying Lean code.

What remains is to establish that the deepest estimates hold together on the same mathematical objects and to resolve the obligations explicitly identified in this work. If those arguments withstand academic scrutiny and the remaining obligations are discharged, the result will be a conventional mathematical proof that can be read and independently verified on its own terms.

The aim is not simply to make an extraordinary proof readable. It is to make its fundamental mathematics clearly understood.

\clearpage
\hypertarget{abstract}{%
\section{Abstract}\label{abstract}}

We reconstruct Levent Alpöge's proof of the Generalized Riemann Hypothesis for Dirichlet L-functions from the shorter Lean formalization at commit \texttt{72fead1}. The formal theorem places every zero in the critical strip on the line \(\operatorname{Re}(s) = 1/2\), including the nontrivial zeros of the Riemann zeta function. The proof compares geometric and arithmetic bounds on an index-corrected covolume. The leading terms cancel and leave a one-sided bound for a weighted, smoothed sum over prime powers. A suitable quadratic twist and Landau's lemma turn this bound into nonvanishing to the right of the critical line. The functional equation handles the other side. We trace the argument through the relevant Lean declarations and distinguish written proofs from cited results and dependencies still open to expert review. This is a reconstruction of the formal proof, not a new proof. The written account is conditional on the open items listed in §9.

\begingroup\small\setlength{\parskip}{0pt}\makeatletter\renewcommand{\l@section}{\@dottedtocline{1}{0em}{0em}}\makeatother
\tableofcontents
\endgroup
\clearpage
\hypertarget{to-the-reader}{%
\section{To the reader}\label{to-the-reader}}

On 20 November 2026 Levent Alpöge announced a proof of the Riemann Hypothesis and its generalization to Dirichlet L-functions. He developed the proof with Claude and released it as Lean code. The Lean FRO and the Mathlib Initiative certified the formal statement and proof of the Riemann Hypothesis in that release. Independent builds have since reproduced the formal check of the shorter version we follow here.

A machine can check that each step follows. A mathematician reading a proof wants to see why those steps belong together. Which idea makes the argument possible? Where does it bear the most weight? What might it teach us beyond the theorem it proves?

Luke Sernau and colleagues at Anthropic produced the shorter formal version with Claude. This account\textquotesingle s companion modules condense that development into roughly 220,000 words of mathematical English. More than two million words of detailed translations sit behind them. Both counts include the formulas. We write in the familiar language of definitions, lemmas and proofs, using classical notation wherever it makes the reasoning easier to follow. We also keep the Lean declarations close at hand so that a reader can move from a line of prose back to the formal argument it describes.

The proof is Alpöge's work with Claude. This reconstruction claims no priority for the mathematics. Other accounts take different paths through the argument. They include Michael Rubinstein's outline, Michael Simkin's prose edition, Yutian Li's exposition, Jimmie Adriazola's reconstructions, the reconstructions of Baiying Liu and Jiewen Wang, and the \emph{rh-lean-roadmap} exposition. Further accounts include the expositions of William D. Banks, Olga Holtz and Vincent Liu, Paul D. Nelson's exercises and Jose Brox's distillation. We hope readers will set them alongside this one. Where the accounts disagree, that is a good place to look closely.

Claude wrote the account for and with the project's editor. GPT, Grok and Gemini reviewed it in several rounds, and the archive contains records of those reviews. The editor read an earlier edition. To our knowledge no specialist has refereed this reconstruction. We hope its notation and organization let experts work through it as they would any mathematical argument: follow a definition into a calculation, put a theorem beside the place it is used and see whether every hypothesis is in hand. If you want one place to start, take the determinant comparison in §§4--6. Section 9 says what has been proved in prose, what rests on cited results and what still needs scrutiny. We welcome corrections and will credit them in later editions.

The invitation is also for readers who have never worked through a proof in number theory. You need not follow every calculation to see what the argument is trying to do. The pages that follow begin with the idea that makes the proof possible.

\clearpage
\hypertarget{why-the-proof-works}{%
\section{Why the proof works}\label{why-the-proof-works}}

The Riemann Hypothesis asks for an absolute answer about an infinite world. Observation alone can never give it one. There is no last prime to count and no last zero to check. A proof has to give a reason that holds even where we cannot look.

For decades mathematicians pushed the frontier of what they could check. A single nontrivial zero off the line would have undone the conjecture. In 2021 Dave Platt and Tim Trudgian reported a calculation that took about 7.5 million processor-core hours. They verified that more than 12 trillion zeros lay on the line, up to a height of about three trillion. Yet after all that work the first zero beyond their reach could still have been the exception. Before the proof there was no general argument to say it could not be. \href{https://arxiv.org/pdf/2004.09765}{Platt and Trudgian, Theorem 1 and §2}

A computer figures in both stories, but it was asked a different question each time. In the earlier work it checked what happened within a vast but finite range. In Alpöge's work it checked an argument that applies no matter how far along the line we go.

Why should the position of a zero matter? Because the zeros help govern the way the primes depart from their expected distribution. A zero farther to the right can leave a disturbance that grows faster as we count higher. So the question becomes whether the primes can stray far enough to make room for such a zero.

Alpöge's proof finds an answer in an unexpected place. It constructs a family of independent functions and measures the volume they span. The square of that volume is called the Gram determinant. Geometry gives a ceiling for its size. Arithmetic gives a floor once the costs of completing the family to a basis and accounting for denominators are taken into account.

The remarkable part is how the family is built. When the two bounds are put on the same scale, they share an enormous leading term that falls away. What remains is sensitive to a much smaller quantity: how far a carefully weighted and smoothed count of primes and prime powers runs ahead of its expected value. That excess enters the geometric bound with a minus sign. The farther the count runs ahead, the lower the ceiling comes. It can descend only so far before it meets the floor.

To test a proposed zero to the right of the critical line, the proof chooses an auxiliary quadratic field so that a zero of a related function cannot cancel its contribution. The analytic argument then shows that the proposed zero would force the weighted count past the limit the determinant allows. The zero is ruled out. The functional equation rules out the other side by reflection.

The argument never needs to reach the last zero. It shows why there is nowhere else for any of them to be.

\textbf{Where to go next}

\begin{itemize}
\tightlist
\item
  \textbf{General readers} · \protect\hyperlink{life-the-universe-and-res-12-the-proof-for-everyone}{Life, the Universe, and Re(s) = 1/2}
\item
  \textbf{Specialists} · \protect\hyperlink{statement-and-plan}{§1, Statement and plan}
\item
  \textbf{Reviewers} · \protect\hyperlink{the-two-scale-identity-the-main-inequality-and-real-cutoffs}{§§4--6, the determinant comparison} and \protect\hyperlink{status-what-is-proved-what-is-cited-what-remains}{§9, proof status}
\end{itemize}

\clearpage
\hypertarget{life-the-universe-and-res-12-the-proof-for-everyone}{%
\section{Life, the Universe, and Re(s) = 1/2: the proof for everyone}\label{life-the-universe-and-res-12-the-proof-for-everyone}}

\emph{This section needs only high-school mathematics. It explains the proof that computers have checked in the Lean language. The numbered account begins in §1; §9 says which of its steps still await a specialist\textquotesingle s check.}

\textbf{Primes.} A prime is a whole number greater than 1 whose only divisors are 1 and itself: 2, 3, 5, 7, 11, 13, \ldots{} Every whole number greater than 1 is a product of primes in exactly one way, apart from the order of the factors: for example, \(12 = 2 × 2 × 3\). Primes are the atoms of arithmetic.

\textbf{Counting them.} Primes thin out as numbers grow. Near a large number \(x\), about one number in every \(\log x\) is prime, where log is the natural logarithm; near a million, that is about one number in 14. Mathematicians count primes with a weight: each prime \(p\) up to \(x\) counts \(\log p\), and so does each of its powers \(p^2, p^3, …\) up to \(x\). Call this weighted count \(ψ(x)\). The prime number theorem, proved in 1896, says that \(ψ(x)/x\) tends to 1 as \(x\) grows.

\textbf{The question.} How close? In 1859 Bernhard Riemann tied the answer to the zeros of a function now called the Riemann zeta function, \(ζ(s)\), where \(s\) is a complex number. He conjectured that all of its zeros in a certain vertical strip lie on one line, the line where the real part of \(s\) is 1/2: Re(s) = 1/2. This is the Riemann Hypothesis. It is equivalent to a statement about primes: the weighted count \(ψ(x)\) differs from \(x\) by at most a constant times \(\sqrt{x}⋅(\log x)^2\). Assuming it, Lowell Schoenfeld showed in 1976 that the difference is less than \(\sqrt{x}⋅(\log x)^2/(8π)\) for every \(x\) greater than 73.2; when \(x\) is a trillion, the difference is therefore less than about 30.4 million, about 0.003\% of \(x\). For 167 years the question remained open.

\textbf{What changes for progressions?} Among primes greater than 3, every prime leaves a remainder of 1 or 2 when divided by 3. We can count the two groups separately. Their expected shares of the weighted count are each \(x/2\). For a fixed modulus \(q\), the same idea applies to every remainder that shares no factor with \(q\) other than 1. Dirichlet characters let us separate those counts. The Generalized Riemann Hypothesis for their L-functions controls the fluctuations within each group.

\textbf{How arithmetic measures size.} The fraction \(1/12\) looks small on a ruler. Now measure it by the prime powers in its denominator. Because \(12 = 2^2 × 3\), its sizes at 2 and 3 are 4 and 3. Every other prime gives it size 1. Multiply all the measurements together and the result is \(1/12 × 4 × 3 = 1\). This is an example of the product formula. A nonzero rational number that is small by one measure must make up for it somewhere else.

\textbf{Where the primes enter.} The proof carries functions between symmetry groups in a succession of \(m\) steps called theta lifts. It measures their combined size by a Gram determinant, the square of the volume that the lifted functions span. The two estimates in the preceding essay come from different ways of measuring these functions.

\begin{itemize}
\tightlist
\item
  At selected primes, suitable combinations of the functions are divisible by known prime powers. Dividing those out makes them smaller. An exact identity relates that saving to a smoothed prime sum.
\item
  For the arithmetic estimate the proof adds enough functions to complete a basis. It applies the product formula to a suitable algebraic multiple of the resulting determinant and accounts for the extra functions and the denominators.
\end{itemize}

\textbf{Why smooth the count?} In the proof's auxiliary sum a prime power \(n\) contributes an extra factor \(1/n − 1/x\) when \(n ≤ x\). At the moment it enters the sum, \(x = n\) and this factor is zero. Its contribution grows gradually as \(x\) increases. The proof controls the excess of this smoothed sum above its expected value, not a raw count of primes. Only an upper bound is needed.

\textbf{Why \(\sqrt{x}\)?} More rounds shrink one term, which has size roughly \(1/m\), but the costs of the construction also rise. The proof chooses between \(\sqrt{x}\) and \(2\sqrt{x}\) rounds. After allowing for the remaining factors, the upper bound is \(x^{−1/2+ε}\) for each fixed \(ε > 0\) once \(x\) is large enough. This is the accuracy that GRH predicts for such sums. Section 4 shows exactly where the small allowance \(ε\) enters.

\textbf{The last step.} A zero-density theorem shows that for most of these auxiliary fields the related functions have no zeros in a given region. So the proof can choose one field for which no auxiliary zero can cancel the effect of a proposed zero to the right of the line Re(s) = 1/2. A classical theorem of Edmund Landau then rules out that proposed zero, so \(ζ\) has no zeros to the right of the line. A symmetry of \(ζ\), its functional equation, rules out zeros to the left of the line within the strip. So the zeros in the strip all lie on the line. The same argument covers a whole family of related functions, the Dirichlet L-functions, whose functional equations pair each one with a partner in the family (the function of the conjugate character): that is the Generalized Riemann Hypothesis for them.

\hypertarget{how-the-proof-works-the-mechanism}{%
\section{How the proof works: the mechanism}\label{how-the-proof-works-the-mechanism}}

This section summarizes the formal argument; §9 gives the status of each step in the written account. Write \(L = \log b\) and \(R\) for the total remainder of §4: the sum over \(τ ∈ Φ_a\) of \(s_{\mathrm{fin}}(a,τ) − s_{\mathrm{main}}\). Here \(s_{\mathrm{main}}\) is the predicted main term for the average over these places. Subtracting the observed average would make the sum zero. \(R\) has a sign, and nothing below assumes that it is nonnegative. The argument has five steps.

\begin{enumerate}
\tightlist
\item
  \emph{Reduction to a prime-sum bound} (§2). Fix \(q_0\), a positive multiple of 18480, and for each prime \(d ≡ q_0/2 − 1 \pmod{q_0}\) put \(K = ℚ(\sqrt{−d})\). \(R_{q_0}\) is the remainder of a smoothed sum of \(Λ(n)(1 − χ_K(n))\) over \(n ≡ 1 \pmod{q_0}\). It suffices to prove, for every such \(d\) and every \(ε > 0\), that \(R_{q_0}(y) ≤ y^{−1/2+ε}\) for all sufficiently large \(y\). Indeed, given a proposed zero \(ρ ≠ 1\) with \(\operatorname{Re} ρ > 1/2\), choose \(β\) with \(1/2 < β < \operatorname{Re} ρ\); \(β\) is chosen separately for each proposed zero, and the bound is used with \(ε = β − 1/2\). A zero-density estimate supplies a \(d\) in the required class whose quadratic twists have no zeros with \(β ≤ \operatorname{Re} s\) and \(\lvert\operatorname{Im} s\rvert ≤ H\), where \(H = \lvert\operatorname{Im} ρ\rvert\). For \(s ≠ 1\) with \(β < \operatorname{Re} s\) and \(\lvert\operatorname{Im} s\rvert ≤ H\), the residue of the transform of \(R_{q_0}\) at \(s\) is \(n(s)/(φ(q_0)s(1 − s))\), where \(n(s) = \sum_ψ \operatorname{ord}_s E_ψ ≥ 0\) is the number of zeros at \(s\), counted with multiplicity, of the entire functions \(E_ψ\) for \(ψ\) modulo \(q_0\) (\(E_ψ\) is \(L(s, ψ)\), times \(s − 1\) for the principal character). The transform has no pole at \(s = 1\). The residue is nonnegative at real points to the right of \(β\), and Landau\textquotesingle s lemma forces it to vanish at \(ρ\). The order matters: the bound is proved for every \(d\), and \(d\) is chosen afterwards, for this \(ρ\). The zero-density step needs \(β > 1/2\).
\item
  \emph{Encoding} (§§3--4). For fixed \(q_0\) and \(d\), the data fix a CM field \(E = K(ζ_{q_1})\) with \(f = x^{11+o(1)}\) infinite places and a weight at each place: \(b\) on a sparse set \(Φ_b\), and \(a/x_1\) elsewhere, with \(a = xb\). The two-scale identity writes \(R = a(\#Φ_b⋅(R_{q_0}(x) − R_{q_0}(x_1)) + \#Φ_a⋅R_1(x_1))\).
\item
  \emph{An upper bound} (§6, Theorems A and B). Theorems A and B give \(n\) independent forms in the target space, normalized Poincaré images of short integral source forms, with \((1 − 4/b^2)d_T ≤ n ≤ d_T\), where \(d_T\) is the target dimension; their sizes are measured through their lifts by chains of \(m\) theta lifts. At each prime \(p < x_1\) that does not split in \(K\), the chains have \(p\)-adic valuation at least \(\mathrm{gain}_p − \mathrm{err}_p\), a gain less a loss, on a submodule of controlled colength (Theorem 21.1). The proof rescales by \(c_B = \prod p^{−⌊\mathrm{gain}_p − \mathrm{err}_p⌋}\), over these primes and the level \(N\), and \(2 \log c_B ≤ −2\sum_p \mathrm{gain}_p⋅\log p + 2(faL^3 + b)\). The gain identity, \(h − m⋅R + 2\sum_p \mathrm{gain}_p⋅\log p = m⋅\#Φ_a⋅s_{\mathrm{main}} + m⋅k⋅\sum_τ s_∞(κ(τ))\), where \(h\) is the main amount of §4, turns the rescaling into the term \(−m⋅R\). With the archimedean size estimates (Stirling\textquotesingle s formula, the CM period of Chowla and Selberg, and a saving from the level \(N\)), every conjugate of the chain lift of each rescaled form has squared norm at most \(e^{h − m⋅R + ℰ}\), with \(ℰ = faL^4\), and Hadamard\textquotesingle s inequality gives \(c = n(h − m⋅R + ℰ)\) as a bound for the logarithm of the Gram determinant of every conjugate of the lifted family. The rescaled forms are integral only on the submodules, so the family has bounded index rather than being integral; Theorem A(b) bounds the index by \(δ_I\).
\item
  \emph{A lower bound} (§5, Theorem C). The product formula cannot be applied to the family\textquotesingle s Gram determinant directly. Theorem C first completes the family to a basis with at most \(4d_T/b^2\) auxiliary forms. For each isomorphism \(ι\) of \(ℂ\) with an algebraic closure of \(ℚ_ℓ\) it passes to a twist from the regular family (§7), built from Galois representations and Selmer bounds (§8), which controls the inverse Hecke-value ratios and the projection denominators. The height lemma of §5 is then applied to the Gram determinant of the completed basis before twisting, a nonzero complex number: a suitable multiple of it is algebraic, because its 2-adic size is bounded uniformly in \(ι\), and the product formula applies to the norm of that multiple. The height is controlled through the index \(δ_I\), the auxiliary scalars and the height of the untwisted-to-twisted volume ratio \(Z(1)/Z(θ(ι))\), and the result is the lower bound \(d_T(h − 3ℰ) ≤ c + 2δ_I\), with the index allowance \(2δ_I\) included.
\item
  \emph{Cancellation} (§4). Put \(I = 10faL^3⋅\log(1 + 2b^2)\), so that \(δ_I = d_T⋅I\). The main amount \(h\) is enormous and sits on both sides. Since \(h + ℰ ≥ 0\) and \(n ≤ d_T\), the two bounds give \(n⋅m⋅R ≤ d_T(4ℰ + 2I)\). The data give \(4/b^2 ≤ 1/2\), so \(n ≥ (1 − 4/b^2)d_T ≥ d_T/2 > 0\), that is, \(d_T ≤ 2n\). Since \(\log(1 + 2b^2) ≤ 2L + 2\) and \(L\) is large (\(88L + 80 ≤ L^2\), §4), \(2|4ℰ + 2I| ≤ faL^5\), and dividing by \(n > 0\) gives \(m⋅R ≤ faL^5\). Substituting the two-scale identity into this inequality, and then dividing by the positive number \(a⋅m⋅\#Φ_b\) and using \(f = φ(q_0)⋅\#Φ_a\) and \(\#Φ_a ≤ L⋅\#Φ_b\), gives \(R_{q_0}(x) ≤ φ(q_0)L^6/m + |R_{q_0}(x_1)| + L⋅|R_1(x_1)|\). Now fix \(ε > 0\) and build the data with \(δ = \min(1/200, ε/7)\), so that \(L ≤ 2x^δ\). The prime number theorem in progressions (§3), taken with an exponent \(B > 24/δ\), makes both remainders at the much larger scale \(x_1\) at most \(x^{−2}\), and \(m ≥ \sqrt{x}\) then gives \(R_{q_0}(x) ≤ (64φ(q_0) + 3)⋅x^{−1/2+6δ}\) for all large integers \(x\). For real \(y ≥ 2\), \(R_{q_0}(y) ≤ R_{q_0}(⌊y⌋) + 26/y\), which is at most \(y^{−1/2+7δ}\) for large \(y\), and \(7δ ≤ ε\). This is the bound that step 1 needs.
\end{enumerate}

\emph{Two separate limits.} The arithmetic limit comes from the estimates. The bound on the inverse Hecke-value ratios uses \(fmb/k + 3x^{34} ≤ fxbL^3/(mk)\), and since the extra term is positive this forces \(m^2 < xL^3\). That is the balance between a gain linear in \(m\) and a cost quadratic in \(m\) that Rubinstein\textquotesingle s outline describes in its §10. These estimates are sufficient for the proof, not shown to be necessary. A sharper form of this one comparison would leave room for larger \(m\), but other estimates of the proof as written set the same limit: the allowed loss at the level \(N\) in Theorem A forces \(2m^2 ≤ xL^2\) (one step of its proof even needs \(m^2 ≤ 2xL^{7/6}\)), and the lift-volume height forces \(3m^2 < xL^2\) (Research Notes 36 and 37). Whether the square-root scale is intrinsic to the method is open. The analytic limit is independent of it: step 1 needs \(β > 1/2\), and a stronger prime-sum bound would not by itself carry that step across the critical line.

\hypertarget{about-this-account}{%
\section{About this account}\label{about-this-account}}

\textbf{How to read this paper and its supplements.} Theorem 1.1 reports the result of the formal development. This exposition depends on the inputs in §9. Supplement A gives a classical reduction, whose Theorem 1.1 is a conditional form of the theorem, and the supporting modules. Its Appendices G, I and J explain why the same family must meet both determinant bounds. Supplement B maps the argument to the formal source and records open obligations. Supplement C, the classical proof library in the research package, holds the source\textquotesingle s full translation of each task result, item by item; Supplements A and B cite its items. For a quick overview, the eight whiteboards in the package\textquotesingle s whiteboards/ folder sketch the argument board by board; they were drawn against an earlier version and summarize it, and the text governs.

\begin{itemize}
\tightlist
\item
  \textbf{Source map.} The chain runs from a hypothetical zero off the critical line, through the main inequality and Theorems A, B and C, to the regular family of twists. The source map identifies the corresponding formal declarations.
\item
  \textbf{Use of the literature.} The Galois-representation step, for example, rests on published theorems (Labesse, Allen and others), not on the source\textquotesingle s own 19,000-line reconstruction of that theory.
\item
  \textbf{Cross-checks.} All 17,317 input locators of the translated Lean files open at the pinned source. Of 296 citations of translated items in Modules 1--29, the 178 that give a declaration and its locator were checked by name, locator and status, and the other 118, which state what an item says, were read side by side with the item\textquotesingle s statement (Research Note 33). The rounds of checking have found and fixed real errors. Two checkers come with the package. checks/\allowbreak{}check\_\allowbreak{}release.py runs the release checks with negative controls. The earlier lab, archive/\allowbreak{}03\_\allowbreak{}Annotated\_\allowbreak{}Working\_\allowbreak{}Edition/\allowbreak{}Annotated\_\allowbreak{}Project/\allowbreak{}tools/\allowbreak{}lab/\allowbreak{}proof\_\allowbreak{}lab.py, re-runs selected arithmetic, inequality and source-locator checks on an earlier edition, and tests for errors that readers found and that were corrected. Neither is a proof checker, and none of this proves that every dependency is closed.
\end{itemize}

\textbf{How to read it.} §§1--8 give the argument, from the statement down. §9 records what is proved, what is cited and what is open. §10 maps each step to its module and to the translated Lean files; Supplement B gives the source declarations. §11 draws the argument together and says where a specialist might start. The status labels (PROVED, PROVED-REL, CITED, RETAINED, Reported) follow the dependency ledger.

\textbf{License.} This account, its supplements and the project\textquotesingle s other written material are licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0), \url{https://creativecommons.org/licenses/by/4.0/}, to the extent that the editor holds the rights in them: anyone may share and adapt them, for any purpose, provided they give appropriate credit, provide a link to the license and indicate if changes were made. The project\textquotesingle s software, its build scripts and checks, remains dedicated to the public domain under CC0 1.0, and earlier versions keep the licenses under which they were issued. Material quoted from the Lean source, or translated closely from it, keeps that source\textquotesingle s Apache License 2.0; third-party quotations remain subject to their respective rights and applicable exceptions; and other third-party material in the package, such as the published logs of the independent builds, keeps the terms under which its authors published it. The package\textquotesingle s LICENSE file has the details.

\hypertarget{statement-and-plan}{%
\section{1. Statement and plan}\label{statement-and-plan}}

\textbf{Theorem 1.1 (Dirichlet GRH).} For every \(N ≥ 1\) and every Dirichlet character \(χ\) mod \(N\), primitive or not, \(L(s, χ)\) has no zero with \(\operatorname{Re} s > 1/2\). For a principal \(χ\) the point \(s = 1\) is a pole, not a zero. By the functional equation, every zero of \(L(s, χ)\) with \(0 < \operatorname{Re} s < 1\) then has real part 1/2: GRH for Dirichlet L-functions. In the same way every zero of \(ζ\) other than the trivial zeros \(−2, −4, …\) has real part 1/2 (the pole at \(s = 1\) is excluded): the Riemann Hypothesis.

This is a human-readable account of the Lean proof by Levent Alpöge with Claude, pinned at lsernau/\allowbreak{}grh-lean, commit 72fead102f663d5c7a407964a13dc0cf9d977207. Supplement B identifies the formal steps being reconstructed. §§2--5 prove the outer chain, relative to the inputs each section names. §§6--8 state the deep inputs and say where their proofs are written: the numbered modules and the task-pack translations. The account is conditional on the open items of §9; it is not a certified proof.

The proof concludes in §2 using the one-sided estimate of §4. The supporting results are developed in §§3--8.

\textbf{Status labels.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.2154}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.7846}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
PROVED & Complete proof on paper \\
PROVED-REL & Complete proof relative to named inputs \\
CITED & Published theorem, hypotheses checked \\
RETAINED & Statement translated; proof not written in the modules. The task pack translates the proofs of the RETAINED inputs on the main route, which are then Reported (§9, item 1) \\
Reported & Checked by one reader only, named where the label is used (Claude for the modules, the GPT pipeline for the task-pack translations); no second reviewer yet \\
\end{longtable}

\textbf{The order of the proof.}

\begin{enumerate}
\tightlist
\item
  Admissible data exist at every large scale \(x\) (§3).
\item
  Galois representations attached to automorphic forms on definite unitary groups exist, with local--global compatibility at every place used (§8).
\item
  From them, a regular family of twists exists: one twist per coefficient prime \(ℓ\) and isomorphism \(ι\), good for all powers at once (§7).
\item
  Theorems A, B and C hold on one common lattice of automorphic forms (§§5--6).
\item
  Together they give the main inequality, then a one-sided bound on a prime sum for each admissible quadratic prime \(d\) (§4).
\item
  For a putative zero \(ρ\), a number \(β\) between 1/2 and \(\operatorname{Re} ρ\) and then a single good \(d\) are chosen, and the criterion rules \(ρ\) out (§2).
\end{enumerate}

Each step holds in the formal proof. In this account each rests on the inputs listed in §9, and §11 asks reviewers to check that Theorems A, B and C are applied to one and the same family.

\textbf{Notation.}

\begin{itemize}
\tightlist
\item
  \(q_0\) is a positive multiple of 18480, and \(d\) is a prime with \(d ≡ q_0/2 − 1 \pmod{q_0}\); then \(d ≡ 7 \pmod{8}\). \(K = ℚ(\sqrt{−d})\), with quadratic character \(χ_K\).
\item
  \(λ(n) = Λ(n)(1 − χ_K(n))\) when \(n ≡ 1 \pmod{q}\), and 0 otherwise.
\item
  \(R_q(y) = \sum_{n≤y} λ(n)(1/n − 1/y) − \log y/φ(q) − c_q\) is the smoothed remainder, where \(c_q\) is a real constant (§3). It is normalized: the smoothed sum grows like \(\log y/φ(q)\), and §3 writes \(R_q(y) = −\int_y^∞ e(t)t^{−2}\, dt\), where \(e(t)\) is the excess of the raw weighted count \(\sum_{n≤t} λ(n)\) over \(t/φ(q)\). So \(R_q\) measures that excess on the scale of \(e(t)/t\), and the bounds of size about \(1/m\) in §4 are bounds for this normalized quantity.
\item
  The data \(D\) carry scales \(x ≤ x_1 ≤ b\), \(a = xb\) and \(L = \log b\). \(m\) is the length of the theta-lift chain, \(f\) the number of infinite places of the CM field \(E\), and \(ℰ = faL^4\) the unit of loss.
\item
  \(ℓ\) is a coefficient prime, with a fixed isomorphism \(ι: ℂ ≅ \bar{ℚ}_ℓ\), and \(d_T\) is the dimension of the target forms. \(d_T\) and the quadratic prime \(d\) are unrelated.
\end{itemize}

\hypertarget{from-a-one-sided-prime-bound-to-grh-and-rh}{%
\section{2. From a one-sided prime bound to GRH and RH}\label{from-a-one-sided-prime-bound-to-grh-and-rh}}

GRH in half-plane form follows from one inequality. It suffices that, for every admissible prime \(d\) and every \(β > 1/2\), the smoothed remainder \(R_{q_0}(y)\) stays below \(y^{β−1}\) for all large \(y\). To rule out a proposed zero \(ρ\), one takes \(β\) between 1/2 and \(\operatorname{Re} ρ\), so \(β\) is chosen separately for each proposed zero. A Landau argument turns the one-sided bound into nonvanishing to the right of \(β\). The functional equation then puts the zeros on the line. Sources: Module 10, §§1--5, and Module 11; status PROVED-REL on the one-sided bound of §4 and on CITED classical analysis.

\textbf{The transform of the remainder} (Proposition 10.4; PROVED on CITED analytic facts). Let \(q ≥ 1\) and let \(d\) be a prime with \(d ≡ 7 \pmod{8}\) and \(d ∤ q\). For a character \(ψ\) mod \(q\), let \(E_ψ\) be \(L(s, ψ)\), multiplied by \(s − 1\) when \(ψ\) is principal. Each \(ψχ_K\), with \(χ_K = (⋅/d)\), is a character mod \(qd\); it is never principal, by the Chinese remainder theorem and nontriviality of the Legendre symbol modulo \(d\). Put

\[G_q(s) = \frac{1}{φ(q)}⋅\left[\sum_{ψ \bmod q} \left(\frac{E'_{ψχ_K}}{E_{ψχ_K}} − \frac{E'_ψ}{E_ψ}\right)(s) − 1\right].\]

Orthogonality gives \(\sum λ(n)n^{−s} = s/(φ(q)(s − 1)) + G_q(s)\) for \(\operatorname{Re} s > 1\), and \(c_q = G_q(1)\) is real. For \(\operatorname{Re} s > 2\) the transform \(T(s) = \int_0^∞ R_q(e^v)e^{(1−s)v}\, dv\) equals \((G_q(s)/s − c_q)/(s − 1)\). So \(T\) is meromorphic, with at most simple poles in \(\operatorname{Re} s > 0\) and none at \(s = 1\). At \(s ≠ 1\) its residue is

\[\operatorname{res}_s T = \frac{\sum_ψ (\operatorname{ord}_s E_ψ − \operatorname{ord}_s E_{ψχ_K})}{φ(q)⋅s⋅(1 − s)}.\]

\textbf{The choice of \(d\)} (Proposition 10.6 and Module 11; PROVED-REL on CITED classical theorems). Let \(β > 1/2\), let \(H\) be real, and let \(a\) be an invertible class mod \(N\) whose primes are \(≡ 7 \pmod{8}\). Some prime \(d ≡ a \pmod{N}\) makes every \(L(s, ξ⋅(⋅/d))\), with \(ξ\) mod \(N\), nonzero in the box \(β ≤ \operatorname{Re} s\), \(\lvert\operatorname{Im} s\rvert ≤ H\).

\begin{itemize}
\tightlist
\item
  Lower \(β\) below 1 if needed, and write \(β = 1/2 + 9η\).
\item
  The zero-density estimate for quadratic twists (Module 11) bounds the bad primes up to \(X\) by \(O(X^{1−η/2})\).
\item
  If every prime of the class were bad, \(\sum_{p≡a} \log p/p\) would converge, against Dirichlet\textquotesingle s theorem.
\end{itemize}

\textbf{The criterion} (Theorem 10.3; PROVED-REL on the choice of \(d\) and CITED Landau\textquotesingle s lemma). Let \(q_0\) be a positive multiple of 8, \(d_0 ≡ 7 \pmod{8}\) prime to \(q_0\), and \(β > 1/2\). Suppose every prime \(d ≡ d_0 \pmod{q_0}\) has \(R_{q_0}(y) ≤ y^{β−1}\) for all large \(y\). Then \(L(ρ, ψ) ≠ 0\) for every \(ψ\) mod \(q_0\) and every \(ρ ≠ 1\) with \(\operatorname{Re} ρ > β\).

\begin{enumerate}
\tightlist
\item
  Choose \(d\) for the box of height \(H = \lvert\operatorname{Im} ρ\rvert\), which contains \(ρ\); the choice lemma holds for every real \(H\), so a real \(ρ\), with \(H = 0\), needs no separate treatment. No twisted factor \(E_{ψχ_K}\) vanishes in the box. So away from 1 the residue of \(T\) there is \(r(s) = n(s)/(φ(q_0)s(1 − s))\), with \(n(s) = \sum_ψ \operatorname{ord}_s E_ψ ≥ 0\).
\item
  For real \(β < s < 1\), \(r(s) ≥ 0\). For \(s ≥ 1\), \(n(s) = 0\), by nonvanishing on \(\operatorname{Re} s ≥ 1\).
\item
  By the eventual bound, it suffices to cover a compact initial interval. Continuity there lets us choose \(C_0 ≥ 1\) with \(f(v) = C_0⋅e^{(β−1)v} − R_{q_0}(e^v) ≥ 0\) for all \(v ≥ 0\). Write \(F(s) = C_0/(s − β) − T(s)\) for the transform of \(f\). Suppose its abscissa of convergence \(σ\) exceeds \(β\). By Landau\textquotesingle s lemma \(F\) is singular at \(σ\). Its meromorphic continuation has at most a simple pole there, so this pole must have nonzero residue. The first term of \(F\) is regular at \(σ\), hence the residue of \(F\) is \(−r(σ) ≤ 0\). But \((t−σ)F(t) ≥ 0\) for real \(t > σ\). Its limit as \(t\) decreases to \(σ\) cannot be negative. This forces the residue to vanish, a contradiction.
\item
  Hence \(T\) has no pole in \(\operatorname{Re} s > β\). So \(r(ρ) = 0\), then \(n(ρ) = 0\), and \(L(ρ, ψ) ≠ 0\).
\end{enumerate}

\textbf{GRH in half-plane form} (Theorem 10.2). Let \(χ\) be a character mod \(q\), and \(\operatorname{Re} ρ > 1/2\). If \(ρ = 1\) and \(χ\) is not principal, \(L(1, χ) ≠ 0\) by Dirichlet; so take \(ρ ≠ 1\).

\begin{itemize}
\tightlist
\item
  Choose \(1/2 < β < \operatorname{Re} ρ\). This \(β\) depends on \(ρ\): each proposed zero gets its own \(β\), and with it its own \(ε = β − 1/2\) below and its own \(d\) in the criterion. There is no need to assume a uniform gap from the line, because §4 gives the bound for every \(ε > 0\). Put \(q_0 = 18480q\) and \(d_0 = 9240q − 1 = q_0/2 − 1\). Then \(d_0 ≡ 7 \pmod{8}\), and \(\gcd(d_0, q_0) = 1\) because \(q_0 = 2(d_0 + 1)\).
\item
  Every prime \(d ≡ d_0\) is admissible. So §4 gives \(R_{q_0}(y) ≤ y^{β−1}\) for all large \(y\), with \(ε = β − 1/2\).
\item
  The criterion gives \(L(ρ, χ') ≠ 0\) for the character \(χ'\) mod \(q_0\) induced by \(χ\). Since \(L(s, χ') = L(s, χ)⋅\prod(1 − χ(p)p^{−s})\) over the primes \(p \mid q_0\) with \(p ∤ q\), \(L(ρ, χ) ≠ 0\).
\end{itemize}

\textbf{Zeros on the line} (Proposition 10.1). Let \(L(s, χ) = 0\) with \(0 < \operatorname{Re} s < 1\). Then \(L(s, χ^*) = 0\) for the primitive character \(χ^*\) inducing \(χ\), since the removed Euler factors have no zeros in \(\operatorname{Re} s > 0\). The functional equation gives \(L(1 − s, \bar{χ}^*) = 0\). Neither \(s\) nor \(1 − s\) lies in \(\operatorname{Re} > 1/2\), so \(\operatorname{Re} s = 1/2\). For \(ζ\), exclude 0, the pole and the trivial zeros, and apply the same argument to the character mod 1.

\hypertarget{the-prime-number-inputs-and-the-admissible-data}{%
\section{3. The prime-number inputs and the admissible data}\label{the-prime-number-inputs-and-the-admissible-data}}

The three prime estimates used here are unconditional. They require no assumption of RH or GRH. The prime number theorem for a fixed modulus controls the remainders at the large scale \(x_1\). Siegel--Walfisz in short windows builds the data. The zero-density estimate of §2 chooses \(d\).

\textbf{The prime number theorem in the class 1 mod \(q\)} (Lemma 10.8; PROVED on the CITED prime number theorem for a fixed modulus). Let \(d\) be an odd prime and \(q ≥ 1\) with \(d ∤ q\). In this lemma use the Legendre character \(χ_d(n) = (n/d)\) in \(λ\) and \(R_q\). For odd prime \(d\), this agrees with the quadratic character of \(ℚ(\sqrt{−d})\) precisely when \(d ≡ 3 \pmod{4}\), when the field discriminant is \(−d\). In particular, this includes the admissible case \(d ≡ 7 \pmod{8}\) and hence agrees with \(χ_K\) of §1 in that case. For every \(B\), \(|R_q(y)| ≤ (\log y)^{−B}\) for all large \(y\).

\begin{enumerate}
\tightlist
\item
  Let \(e(t) = \sum_{n≤t} λ(n) − t/φ(q)\). By orthogonality, \(e(t)\) is a combination of the prime sums of \(ψ\) and \(ψχ_d\) over the characters \(ψ\) mod \(q\). Each \(ψχ_d\) is a nonprincipal character mod \(qd\), so only the principal \(ψ\) gives a main term, and \(e(t) = O(t⋅e^{−c\sqrt{\log t}})\). A possible exceptional zero of the fixed modulus is absorbed for large \(t\).
\item
  Partial summation gives \(c_q = \int_1^∞ e(t)t^{−2}\, dt\). Then \(R_q(y) = −\int_y^∞ e(t)t^{−2}\, dt = O((1 + \sqrt{\log y})⋅e^{−c\sqrt{\log y}})\).
\end{enumerate}

\textbf{Continuity of \(R_q\)} (Lemma 10.7; PROVED). Chebyshev\textquotesingle s bound gives \(|e(t)| ≤ 13t\). Hence \(|R_q(z) − R_q(y)| ≤ 13(z − y)/y\) for \(1 ≤ y ≤ z\), and \(R_q(y) − R_q(⌊y⌋) ≤ 26/y\) for \(y ≥ 2\).

\textbf{Admissible data} (Module 12 and task DA-01; PROVED-REL on CITED Siegel--Walfisz, finiteness of class numbers and Fermat\textquotesingle s two-squares theorem). For \(0 < δ < 1/100\) and every large integer \(x\) there are data \(D\) with \(D.x = x\) and the following fields. These are selected fields of the admissible record; Module 12 and task DA-01 give the complete hypotheses.

\begin{itemize}
\tightlist
\item
  \textbf{Scales.} \(x_1 = ⌊\exp(x^{δ/6})⌋\), \(x^δ ≤ \log b ≤ x^δ + 1\) and \(a = xb\). Also \((\log b)^{100} ≤ x\), \(x^{10^6} ≤ x_1\), \(x_1^{10^6} ≤ b\) and \((\log x_1)^6 ≤ \log b\), and \(b\) is a multiple of \(q_1x_1\), with \(q_1\) as below.
\item
  \textbf{Chain length and ranks.} \(\sqrt{x} ≤ m ≤ 2\sqrt{x}\), with \(m\) a power of 2 and \(2^s = m^{22}\). The rank \(r\) is a power of 3 in \([x^5, 3x^5]\), \(t = 5r\) and \(k = r + 1 − m\).
\item
  \textbf{The CM field.} \(E = K(ζ_{q_1})\), with \(q_1 = q_0⋅3^c⋅2^s\) and \(c = ⌊\log_3 s⌋ + 5\). Its \(f\) infinite places form the group \((ℤ/q_1)^×\), and \(q_1\) has the same prime factors as \(q_0\). The a-places \(Φ_a\) have class 1 mod \(q_0\) and the b-places \(Φ_b\) class \(−1\). Then \(f = φ(q_0)⋅\#Φ_a\) and \(\#Φ_a ≤ \#Φ_b⋅\log b\). \(Φ_b\) is a sparse subset of the class \(−1\), not the whole class: no \(σ, τ, ρ ∈ Φ_b\) and no prime \(ℓ ≤ kt\) give both \(τ/σ ≡ ±ℓ^i\) and \(ρ/σ ≡ ±ℓ^j\) with \(0 < i < j < l_0(s) = 3^{⌊\log_3 s⌋+4}\), modulo the prime-to-\(ℓ\) part of \(q_1\); the three places need not be distinct and the two signs are independent (Module 12, §3).
\item
  \textbf{The weight.} \(κ = b\) on \(Φ_b\) and \(a/x_1\) elsewhere.
\item
  \textbf{The level.} Two primes \(p_0 ≠ p_1\) in \([b^{10}, b^{11}]\), each \(≡ 1 \pmod{q_2^2}\), with product \(M = α\bar{α}\) in \(K\). Here \(q_2 = (q_0d)^{s+6}\), a multiple of \(q_1d\). A third prime \(N ≡ 1 \pmod{q_2^2}\), with \(\log N\) in \([\log N_−, \log N_− + \sqrt{\log b}]\), where \(\log N_− = m⋅f^{−1}\sum_τ \log κ(τ) + (m − 1)⋅\log(M⋅\mathrm{rd}_E/(2π)) − (15/2)⋅\log b\), so that \(\log N ≥ 101⋅\log b\), and \(N = β\bar{β}\) in \(E\), is the level used by Theorem A (§6 and Module 12, §4).
\end{itemize}

The construction picks primes in short windows of a class modulo a varying modulus \(Q = M_0^j ≤ W^A\). Here \(M_0 = q_0 d\) and \(j = 2(s+6)\) (Module 12, §5). Siegel--Walfisz, uniform for \(Q ≤ (\log t)^A\), gives the weighted count \(t/φ(Q) + O(t/(\log t)^J)\) for every fixed \(J\). The construction keeps \(W ≤ U\) (Module 12, (SW)). So both ends of the window \([e^U, e^{U+W}]\) have \(\log t ≥ W\), both errors are \(O(e^{U+W}/W^J)\), and the main term is \(e^{U+W}(1 − e^{−W})/φ(Q) ≥ e^{U+W}/(2W^A)\). The window holds the expected share once \(J > A\). Behrend sets, the 2-adic and 3-adic orders, the sparsity of the b-places and a pigeonhole step are PROVED. Module 9, §7 derives from these fields every size inequality used by CRYS-2.

\hypertarget{the-two-scale-identity-the-main-inequality-and-real-cutoffs}{%
\section{4. The two-scale identity, the main inequality and real cutoffs}\label{the-two-scale-identity-the-main-inequality-and-real-cutoffs}}

The one-sided bound comes from one automorphic inequality, \(m⋅\mathrm{rem} ≤ fa(\log b)^5\). Its left side is an exact combination of the prime remainders at the two scales \(x\) and \(x_1\). Sources: Module 10, §§6--8; status PROVED-REL on Theorems A, B and C (§§5--6), the data and the prime number theorem.

\textbf{The two-scale identity} (Lemma 10.11; PROVED from the data fields). Put \(Λ_K(n) = Λ(n)(1 − χ_K(n))\). The infinite places of \(E\) form a group, identified with \((ℤ/q_1)^×\) through the action of \(\operatorname{Gal}(E/K)\) on \(ζ_{q_1}\). For an integer \(ν\) prime to \(q_1\), write \([ν]\) for the place whose class is \(ν\); for \(ν\) not prime to \(q_1\) the source sets \([ν] = 1\), the identity place. For \(n ≥ 1\) and a place \(τ\), \(−nτ\) denotes the product \([−n]⋅τ\) in this group. If \(n\) is not a unit modulo \(q_1\), then \(−nτ = τ\). Such an \(n\) shares a prime factor with \(q_0\), because \(q_1\) and \(q_0\) have the same prime factors, so \(n ≢ 1 \pmod{q_0}\); and for \(τ ∈ Φ_a\) the place \(−nτ = τ\) is an a-place, never a b-place. Sums over \(n\) start at \(n = 1\). Define

\begin{itemize}
\tightlist
\item
  \(s_{\mathrm{fin}}(y, τ) = \sum_{n≤a} Λ_K(n)(y/n − κ(−nτ))_+\);
\item
  \(s_{\mathrm{main}} = a(\log a − f^{−1}\sum_τ \log κ(τ) + c_1)\), where \(c_1\) is the constant \(c_q\) at \(q = 1\) in the definition of \(R_q\) in §1;
\item
  \(\mathrm{rem} = \sum_{τ∈Φ_a} (s_{\mathrm{fin}}(a, τ) − s_{\mathrm{main}})\).
\end{itemize}

Then

\[\mathrm{rem} = a⋅(\#Φ_b⋅(R_{q_0}(x) − R_{q_0}(x_1)) + \#Φ_a⋅R_1(x_1)).\]

The key step counts places. As \(τ\) runs over \(Φ_a\), the place \(−nτ\) lies in \(Φ_b\) for exactly \(\#Φ_b\) values of \(τ\) when \(n ≡ 1 \pmod{q_0}\), and for none otherwise. This needs \(q_1\) to have no prime factors outside those of \(q_0\). The rest is the definition of \(R_q\) in the form \(\sum_{n≤A,\ n≡1\ (q)} Λ_K(n)(A/n − A/z)_+ = A(R_q(z) + \log z/φ(q) + c_q)\). Here \(A\) is an integer, \(0 < z ≤ A\) and the sum runs over \(1 ≤ n ≤ A\). It is applied at \((q, z) = (1, x_1)\), \((q_0, x)\) and \((q_0, x_1)\), and the constants cancel.

\textbf{The main inequality} (Theorem 10.12; PROVED-REL on Theorems A, B and C). Let \(d_T\) be the dimension of the target forms, \(ℰ = fa(\log b)^4\), and \(h\) the main amount, \(h = m⋅k⋅\sum_τ(s_∞(κ(τ)) − s_{\mathrm{fin}}(κ(τ), τ))\) over the infinite places \(τ\) of \(E\), with \(s_∞(j) = \log j! + j⋅\log(M/Ω)\), \(M = p_0p_1\) and \(Ω = e^{c_K}⋅2π/\mathrm{rd}_E\) the CM period of leaf C12. Here \(c_K = γ − \operatorname{Re} L'/L(1, χ_K)\) is the Chowla--Selberg constant and \(\mathrm{rd}_E\) the root discriminant of \(E\). The same \(Ω\) enters the size estimates of the lifts. Then \(m⋅\mathrm{rem} ≤ fa(\log b)^5\).

\begin{enumerate}
\tightlist
\item
  Theorem B gives translates \(T\) with \(\#T⋅\dim ≤ 5d_T⋅\log(1 + 2b^2)\), whose images span at least \((1 − 4/b^2)d_T\) dimensions. Choose a basis \(y_1, …, y_n\) of that span made of images of the short integral forms of Theorem A. Then \(d_T/2 ≤ n ≤ d_T\).
\item
  Hadamard\textquotesingle s inequality gives the upper bound: the Gram determinant of the lifts of \(y_1, …, y_n\) (the square of their covolume) is at most \(e^c\) in absolute value, and so is that of every conjugate, with \(c = n(h − m⋅\mathrm{rem} + ℰ)\). Theorem A(b) bounds the index of the family by \(δ_I = 10d_T⋅\log(1 + 2b^2)⋅fa(\log b)^3\).
\item
  Theorem C gives the lower bound \(d_T(h − 3ℰ) ≤ c + 2δ_I\), with the index allowance \(2δ_I\) included. Its proof completes the family to a basis and passes to twists (§5), but the bound is for the family \(y_1, …, y_n\) itself. Since \(h ≥ 0\) (Lemma 10.13, from the sizes of the data) and \(n ≤ d_T\), this leaves \(n⋅m⋅\mathrm{rem} ≤ d_T(4ℰ + 20 \log(1 + 2b^2)⋅fa(\log b)^3)\).
\item
  Divide by \(n ≥ d_T/2 > 0\), which needs \(d_T > 0\) from Theorem B. With \(\log(1 + 2b^2) ≤ 2 \log b + 2\) and \(88 \log b + 80 ≤ (\log b)^2\), \(m⋅\mathrm{rem} ≤ fa(\log b)^5\).
\end{enumerate}

\textbf{The one-sided bound} (Lemma 10.9 and Theorem 10.10). Since \(f > 0\), the relations \(f = φ(q_0)\#Φ_a\) and \(\#Φ_a ≤ \#Φ_b⋅\log b\) give \(\#Φ_b > 0\). Substitute the two-scale identity into the main inequality:

\[m⋅a⋅(\#Φ_b⋅(R_{q_0}(x) − R_{q_0}(x_1)) + \#Φ_a⋅R_1(x_1)) ≤ fa(\log b)^5.\]

Divide by the positive number \(a⋅m⋅\#Φ_b\), use \(f/\#Φ_b = φ(q_0)\#Φ_a/\#Φ_b ≤ φ(q_0)\log b\) and \(\#Φ_a/\#Φ_b ≤ \log b\), and bound the two remainders at \(x_1\) by their absolute values:

\[R_{q_0}(x) ≤ φ(q_0)(\log b)^6/m + |R_{q_0}(x_1)| + (\log b)⋅|R_1(x_1)|.\]

This bounds the normalized remainder of §1, not a raw count of primes: its main term is \(1/m\), up to the factor \(φ(q_0)(\log b)^6\). Fix \(ε > 0\), build the data with \(δ = \min(1/200, ε/7)\), and take \(B > 24/δ\) in the prime number theorem of §3. Since \(\log x_1 ≥ x^{δ/12}\), both remainders at \(x_1\) are at most \(x^{−2}\). With \(m ≥ \sqrt{x}\) and \(\log b ≤ 2x^δ\), this gives \(R_{q_0}(x) ≤ (64φ(q_0) + 3)x^{−1/2+6δ}\) for all large integers \(x\). The quantitative continuity estimate of §3 extends this to real arguments. For \(y ≥ 2\) sufficiently large that the integer bound applies to \(⌊y⌋\), \(R_{q_0}(y) ≤ R_{q_0}(⌊y⌋) + 26/y ≤ 2(64φ(q_0) + 3)y^{−1/2+6δ} + 26/y\), since \(⌊y⌋ ≥ y/2\) and the exponent lies in \([−1, 0]\). For large \(y\) the right side is at most \(y^{−1/2+7δ}\), and \(7δ ≤ ε\). So \(R_{q_0}(y) ≤ y^{−1/2+ε}\) for all large \(y\), for each admissible \(d\) separately. No bound at the small scale \(x\) is assumed. The factor \(x^{−1/2}\) comes from dividing by \(m ≥ \sqrt{x}\); the fast growth of \(\log x_1\) makes the two remainders at \(x_1\) negligible.

\hypertarget{theorem-c-integral-forms-are-long}{%
\section{5. Theorem C: integral forms are long}\label{theorem-c-integral-forms-are-long}}

Theorem C applies to a large independent family of target forms with controlled logarithmic index. Its lower bound allows for the cost of making combinations integral. The proof is a product-formula argument on the twisted lattice of target forms. It uses, at each coefficient prime, the one twist \(θ(ι)\) of the regular family. Sources: Module 10, §9; task L7-09.

\textbf{Statement} (Theorem 10.16; PROVED-REL on the twisted-lattice inequality, AUX, RF, L7 and DATA). Let \(y_1, …, y_n\) be independent target forms with \(n ≥ (1 − 4/b^2)d_T\), index at most \(δ_I\) and log Gram determinant at most \(c\) at every conjugate. Then \(d_T(h − 3ℰ) ≤ c + 2δ_I\).

\textbf{Heights} (Lemma 10.14; PROVED). A family \((y_ι)\), one complex number for each isomorphism \(ι: ℂ ≅ \bar{ℚ}_ℓ\), over all primes \(ℓ\) (\(ι\) determines \(ℓ\)), has height at most \(c\) if there are \(H ≠ 0\), \(α\) and \(h_ℓ ≥ 0\) with three properties:

\begin{itemize}
\tightlist
\item
  \(|σ(H)| ≤ e^α\) for every automorphism \(σ\) of \(ℂ\);
\item
  \(‖ι(H⋅y_ι)‖ ≤ ℓ^{h_ℓ}\) for every \(ι\) over \(ℓ\);
\item
  \(α + \sum_{ℓ∈S} h_ℓ \log ℓ ≤ c\) for every finite set \(S\) of primes.
\end{itemize}

Heights add under products. If a constant \(z ≠ 0\) has height at most \(c\) and \(|σ(z)| ≤ e^{c'}\) for every \(σ\), then \(−c ≤ c'\). Let \(H\) witness the height bound for \(z\). First, \(Hz\) is algebraic over \(ℚ\). Its 2-adic size is bounded uniformly in \(ι\). If it were transcendental, an isomorphism \(ι: ℂ ≅ \bar{ℚ}_2\) could send it to any element transcendental over \(ℚ\) in \(\bar{ℚ}_2\), since both fields are algebraically closed of the same uncountable cardinality, and transcendental elements of arbitrarily large 2-adic size exist, since the algebraic ones are countable. This contradicts the uniform bound. Now apply the product formula to the norm of \(Hz\) from \(ℚ(Hz)\) to \(ℚ\). Each embedding of this number field into \(ℂ\) or \(\bar{ℚ}_ℓ\) extends to an automorphism or isomorphism as above by extending transcendence bases. Thus the same bounds apply to every factor in the norm. Dividing the logarithmic estimates by the degree gives \(0 ≤ α + c' + \sum_{ℓ∈S} h_ℓ \log ℓ ≤ c+c'\), where \(S\) contains the finite primes dividing the numerator or denominator of the norm.

\textbf{The twisted-lattice inequality} (Theorem 10.15, PROVED). A twisted lattice is a finite-dimensional complex space \(V\) with injective linear maps \(Θ_ξ: V → H_ξ\) into inner product spaces, one for each twist \(ξ\) (\(Θ_1\) for the trivial twist); for each \(ι\) and \(ξ\), an \(\ensuremath{\mathcal{O}}_ι\)-module of integral vectors in \(H_ξ\); and, for each prime \(ℓ\), the twists allowed at \(ℓ\). The proof uses two conditions in the definition. The example below shows why the first matters. First, if \(ξ\) is allowed at \(ℓ\), the inner product of a vector integral at \(\bar{ι}\) (\(\bar{ι}(z) = ι(\bar{z})\)) with one integral at \(ι\) is integral at \(ι\). Second, \(H_1\) has coordinates in which the Gram matrix of the inner product is rational and positive definite. The index \(δ_I\) of \(y\) is witnessed by numbers \(e_ℓ ≥ 0\) with \(\sum_{ℓ∈T} e_ℓ \log ℓ ≤ δ_I\) for every finite set \(T\) of primes. For each \(ι\) over \(ℓ\) there is one matrix \(u\) over \(\ensuremath{\mathcal{O}}_ι\), the same for every allowed twist, such that the images \(Θ_ξ(\sum_k u_{ik}y_k)\) of the combinations are integral at \(ι\) for every twist \(ξ\) allowed at \(ℓ\), and \(\det u\) has \(ι\)-adic valuation at most \(e_ℓ\), that is \(|ι(\det u)| ≥ ℓ^{−e_ℓ}\). Without the determinant bound the zero matrix would qualify, and the index would say nothing. The logarithmic bound \(c\) limits the Gram determinant of the conjugates \(σΘ_1y\) by \(e^c\), for every automorphism \(σ\) of \(ℂ\). Fix any positive definite Hermitian inner product on \(V\), so that each \(Θ_ξ\) has an adjoint \(Θ_ξ^*\), and put \(Z(ξ) = \det(Θ_ξ^*Θ_ξ)\), the Gram determinant of the images under \(Θ_ξ\) of an orthonormal basis of \(V\). A change of basis by a matrix \(A\) multiplies every such Gram determinant by \(\lvert\det A\rvert^2\), so the ratio \(Z(1)/Z(ξ)\) does not depend on the inner product chosen. Write \(\mathrm{Gram}(ξ)\) for the Gram determinant, for the inner product of \(H_ξ\), of the images under \(Θ_ξ\) of the completed basis \((y, z)\) below. Complete \(y\) to a basis of \(V\) by forms \(z_1, …, z_{n'}\), chosen once for all \(ι\), and choose for each \(ι\) a twist \(ξ_ι\) allowed at its prime, with the following properties:

\begin{itemize}
\tightlist
\item
  \(γ(ξ) ≠ 0\), and \(γ(ξ)Θ_ξz_i\) is integral at every \(ι\) over \(ℓ\) whenever \(ξ\) is allowed at \(ℓ\);
\item
  \(|σΘ_1z_i|^2 ≤ e^{b_s}\) for every automorphism \(σ\) of \(ℂ\);
\item
  the families \(|γ(ξ_ι)|^{−2}\) and \(Z(1)/Z(ξ_ι)\) have heights at most \(b_d\) and \(b_v\).
\end{itemize}

Then \(c + 2δ_I + n'(b_s + b_d) + b_v ≥ 0\). Without the integral pairing this fails. Take \(V\) one-dimensional, every \(Θ_ξ\) the identity, the integral vectors \(\tfrac{1}{2}\ensuremath{\mathcal{O}}_ι\) at every \(ι\), \(y = 1/2\) with the identity index matrix (\(δ_I = 0\)), and \(n' = 0\). Then \(c = \log(1/4)\) bounds the log Gram determinant and \(Z(1)/Z(ξ) = 1\), so the conclusion would read \(\log(1/4) ≥ 0\). The pairing of 1/2 with itself is 1/4, which is not integral at \(ℓ = 2\). (Module 10, §9.2 states both conditions.) The Gram determinant of any basis of \(V\) is \(\lvert\det A\rvert^2⋅Z(ξ)\), where \(A\) carries an orthonormal basis to it, so \(\mathrm{Gram}(1)/\mathrm{Gram}(ξ) = Z(1)/Z(ξ)\). The proof factors the Gram determinant:

\[\mathrm{Gram}(1) = |γ|^{2n'}\mathrm{Gram}(ξ_ι) ⋅ (|γ|^{−2})^{n'} ⋅ \frac{Z(1)}{Z(ξ_ι)}.\]

Here \(γ = γ(ξ_ι)\). The first factor, the Gram determinant of \(Θ_{ξ_ι}\) applied to \((y, γz)\), has height at most \(2δ_I\). At \(ι\), the index matrix for \(y\) and the scalar \(γ\) for the \(z_i\) carry \(Θ_{ξ_ι}(y, z)\) into the integral vectors, and likewise at \(\bar{ι}\). The integral pairing then bounds the Gram determinant by Cauchy--Binet, with the index matrices at \(ι\) and at \(\bar{ι}\) entering once each. Their determinants cost at most \(e_ℓ\) each, which is the factor \(ℓ^{2e_ℓ}\) behind the height \(2δ_I\). At a conjugate \(σ\), \(σ(\mathrm{Gram}(1))\) is a mixed determinant: it pairs \(σ' = c_0σc_0\) with \(σ\), since \(σ\) need not commute with complex conjugation \(c_0\); the rationality of the Gram matrix \(G\) of \(H_1\) gives \(σ⟨Θ_1v, Θ_1v'⟩ = (σ'Θ_1v)^*G(σΘ_1v')\). Cauchy--Schwarz on the top exterior power, with Fischer and Hadamard, bounds it by \(e^{c + n'b_s}\). The height lemma concludes.

\textbf{The inputs.}

\begin{itemize}
\tightlist
\item
  \textbf{(AUX) Auxiliary forms.} They span the target; their untwisted lifts \(Θ_1 y\) have squared norm at most \(\exp(2x_1^2b^2)\) at every conjugate, and \(γ(ξ)Θ_ξ y\) is integral at every \(ι\) with \(ℓ ∤ \operatorname{Nm} Q(ξ)\). AUX-03.29 supplies \(c(ξ) ∈ ℂ^×\) for every twist. Thus \(γ(ξ) = c(ξ)/c(1) ≠ 0\). Its numerator satisfies \(|c(ξ)|^2 = C⋅\operatorname{Nm} Q(ξ)^e⋅F(ξ)^2\), where \(F\) is the product of the \(m^2\) turn ratios. At \(ξ = 1\) both factors are 1, and \(c(1) ≠ 0\) by the construction (AUX-03.29), so \(C = |c(1)|^2 > 0\). Since \(F ≥ 0\), taking the nonnegative square root gives \(|γ(ξ)| = \operatorname{Nm} Q(ξ)^{e/2}F(ξ)\) (Module 14, §4; Module 19; tasks AUX-01--03).
\item
  \textbf{(RF) The regular family} of §7: for each \(ι\), one twist \(θ(ι)\) with all three properties of §7: \(\operatorname{Nm} Q(θ(ι))\) prime to \(ℓ\), small inverse ratios, and the denominator bounds for both projections.
\item
  \textbf{(L7) The main-term package.} The single-lift heights bound each \(Z_j(1)/Z_j(θ(ι)^j)\) by \(d_T(fa(\log b)^4/m − k⋅\sum_τ(s_∞(κ(τ)) − s_{\mathrm{fin}}(κ(τ), τ)))\). The exchange identity factors \(Z(1)/Z(ξ)\) through the \(m\) single lifts. The ratio heights bound the inverse scalars by \(m^2t⋅x_1\) (Modules 14, 18 and 24A; tasks L7-01--09).
\item
  \textbf{(DATA)} \(2m^2t⋅x_1 ≤ b\), \(4(2x_1^2 + 1/b) ≤ b\), \(b ≤ fa(\log b)^4\), and \(x^{99} + x^{202}b^2 ≤ 2x_1^2b^2\).
\end{itemize}

\textbf{Proof.}

\begin{enumerate}
\tightlist
\item
  Complete \(y\) by \(n' ≤ 4d_T/b^2\) auxiliary forms, so \(n'(2x_1^2b^2 + b) ≤ d_T⋅b\).
\item
  With \(θ\) from (RF), \(|γ(θ(ι))|^{−2}\) has height at most \(2m^2t⋅x_1 ≤ b\).
\item
  \(Z(1)/Z(θ(ι))\) has height at most \(d_T(b + ℰ − h)\). The scalar factor \((\operatorname{Nm} Q(θ(ι))^{e/2}⋅G(θ(ι)))^{−d_T}\) costs \(d_T⋅b\); here \(G\) is the triangular product of the chain (L7-09, I16), not the square-grid product \(F\) of (AUX). The \(m\) single lifts add up to \(d_T(ℰ − h)\), because \(m⋅k⋅\sum_τ(s_∞(κ(τ)) − s_{\mathrm{fin}}(κ(τ), τ)) = h\).
\item
  Theorem 10.15 with \(b_s = 2x_1^2b^2\), \(b_d = b\) and \(b_v = d_T(b + ℰ − h)\) gives \(0 ≤ c + 2δ_I + 2d_T⋅b + d_T(ℰ − h)\).
\item
  Since \(b ≤ ℰ\), this is \(d_T(h − 3ℰ) ≤ c + 2δ_I\). \(∎\)
\end{enumerate}

The same regular family serves every single-lift ratio and the chain ratio. The norm power of \(\operatorname{Nm} Q(θ(ι))\) costs no height at \(ℓ\), because that norm is prime to \(ℓ\).

\hypertarget{theorems-a-and-b-short-integral-forms-and-enough-of-them}{%
\section{6. Theorems A and B: short integral forms, and enough of them}\label{theorems-a-and-b-short-integral-forms-and-enough-of-them}}

Theorems A and B supply the family that Theorem C measures. A makes the integral source forms short and controls the index of their translates. B makes a few translates span almost all of the target. Both are stated on the same source, target and lifts as Theorem C; a different lattice or family cannot be substituted.

\textbf{Theorem A}.

\begin{itemize}
\tightlist
\item
  (a) The ramified source forms are spanned by forms \(φ\), integral at every prime, whose normalized Poincaré images \(P_s φ\) have chain lifts \(Θ_1\) of squared norm at most \(\exp(h − m⋅\mathrm{rem} + ℰ)\) for every translate \(s\) in the finite group and every automorphism \(σ\) of \(ℂ\) (Module 14, Prop. 14.4).
\item
  (b) For every finite set \(T\) of translates, in particular the set that Theorem B provides, every finite family whose members are images \(P_s φ\) with \(s ∈ T\) and \(φ\) an integral ramified source form has logarithmic index at most \(\#T⋅\dim(\mathrm{source})⋅2fa(\log b)^3\), in the lattice of target forms that Theorem C uses (Module 14, Prop. 14.5). This bounds a determinant, not the denominator of each vector.
\end{itemize}

\textbf{Theorem B}. \(d_T > 0\), and some finite \(T\) with \(\#T⋅\dim(\mathrm{source}) ≤ 5d_T⋅\log(1 + 2b^2)\) has image of dimension at least \((1 − 4/b^2)d_T\).

\begin{itemize}
\tightlist
\item
  The route is a spreading estimate with error parameter \((3/2)ε_B\), then a greedy span bound with \(ε_B = (8b^2)^{−1} < 1/16\).
\item
  The first span estimate gives \(1 − 16ε_B = 1 − 2/b^2\). At most another \(2/b^2\) is lost in passing to ramified source forms.
\item
  The quantitative comparison is needed: injectivity of the lift alone does not give the dimension.
\end{itemize}

\textbf{Where they are proved.}

\textbf{Where the negative remainder enters.} Fix the prescribed data, the short source forms and the normalized translates before estimating their lifts. Write \(E_0 = faL^3\) and \(G\) for the sum of the local gains weighted by \(\log p\) over the nonsplit primes below \(x_1\). Regrouping the finite prime-power terms gives

\[h − m⋅\mathrm{rem} + 2G = m⋅\#Φ_a⋅s_{\mathrm{main}} + mk\sum_τ s_∞(κ(τ)).\]

This is an equality. It uses no bound on the remainder at \(x\). The chain estimate on a short source form, followed by projection, bounds the squared norm by the exponential of \(h − m⋅\mathrm{rem} + 2G + 2E_0 + x^{99}\). The same positive rational scalar \(c_B\) that clears the local losses satisfies \(\log c_B ≤ −G + E_0 + b\). It multiplies squared norms by \(c_B^2\) at every conjugate. Thus the gains cancel and the remaining cost is \(x^{99} + 4E_0 + 2b ≤ ℰ\). This deduction depends on the chain and projection estimates and the common local error budget of Theorem A. It does not prove those inputs.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4250}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3875}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Written in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem A, outer consumer & Modules 14 and 21 & PROVED-REL \\
Theorem A: short basis and ramification algebra, CM jet transport, ramified dimension, good projection, factor 32 & Modules 25A, 26A and 27A & PROVED-REL on named level, model and data inputs \\
Theorem A: the divisibility assembled from per-prime estimates; the linear algebra of the elementary divisors, the invariant average and the Pieri fraction & Module 33 & PROVED-REL on named per-prime and local inputs; its linear algebra and the invariant average PROVED \\
Theorem A core: composite seesaw, uniform kernel sizes, non-split divisibility with elementary divisors, summed error & Tasks TA-01--12 and VA-06 & Translated and accepted in the GPT pipeline (Reported); leaf S7 \\
Theorem B, outer consumer, with the near-isometry constant 5 & Modules 14, 20 and 22 & PROVED-REL on B1--B5 \\
Theorem B: bad-type count, local mean and class counts (B4, B5) & Modules 26A and 27A & PROVED-REL on the local mass estimate and the target transfer \\
Theorem B core: unfolding, Bessel construction, second moments, energy bound (B1--B3), mass estimate (B4), target transfer (B5) & Tasks TB-01--20 & Translated and accepted in the GPT pipeline (Reported); leaf S6 \\
Weil-representation analysis used by both & Tasks W-01--13 and Module 28B & Translated (Reported); leaf S8 \\
\end{longtable}

The consumers are proved here, relative to the cores; the cores are translated in full (Reported), and their contracts with the consumers were checked (Research Note 33, §2). §9 lists what remains.

\textbf{Interfaces written out.} The conditional reduction is explicit at three interfaces. The short forms of Theorem A and the spanning estimate of Theorem B are taken from the same Poincaré maps (Supplement A, Proposition 20.3). The determinant comparison of §5 uses one fixed completion and compatible local pairings (Supplement A, Appendices A and B). Module 33 reconstructs the invariant averaging and the finite colength estimates that govern the exceptional-prime Hecke contribution; the transfer of these estimates back to the original integral source forms is stated there as an explicit input. Module 34 traces the order of these choices in the source and proves that the two conjugate local pairings are integral for the actual target lattice. These deductions clarify particular interfaces. They do not by themselves establish the full set of uniform analytic and arithmetic estimates in Hypothesis 2.1 of Supplement A.

\hypertarget{the-regular-family-of-twists}{%
\section{7. The regular family of twists}\label{the-regular-family-of-twists}}

The regular family gives one twist \(θ(ι)\) for each coefficient prime \(ℓ\) and isomorphism \(ι\). That twist works for all \(m\) powers at once: its norm is prime to \(ℓ\), its inverse L-value ratios are small, and its projection denominators are bounded. In the formal proof it is built before Theorem C and never uses it: the file that constructs it does not import, directly or indirectly, the file that proves Theorem C. Sources: Modules 1--9, 13, 22 and 29.

\textbf{What the family gives}. For every isomorphism \(ι: ℂ ≅ \bar{ℚ}_ℓ\), over every prime \(ℓ\) (\(ι\) determines \(ℓ\), so the family is indexed by \(ι\)), there is an \(m\)-fold twist \(θ(ι)\) with three properties:

\begin{itemize}
\tightlist
\item
  \(\operatorname{Nm} Q(θ(ι))\) is prime to \(ℓ\);
\item
  for \(1 ≤ j ≤ m\), each ramified critical pair \(p\) and sign \(s\) satisfy \(‖ι(\operatorname{ratio}(p, θ(ι)^j, s))^{−1}‖ ≤ \exp(e'_ℓ⋅\log ℓ)\), where \(e'_ℓ = (4f + 3)r⋅v_ℓ(G_0) + 2^{−ℓ}\) and \(G_0\) is the order of the product of the groups \(\mathrm{GL}_{rt}\) over the residue fields at the chosen places;
\item
  for every \(1 ≤ j ≤ m\), the good lift clears its projection, and the main pairs satisfy the pairing bound for the star projection with integral inputs, both with denominators at most \((β_ℓ + v_ℓ(\#\mathrm{classes}))⋅\log ℓ\). Here \(β_ℓ\) is the clearing bound of Module 5, §8, and \(\#\mathrm{classes}\) is the number of rank-one standard classes at the chosen level (L7-09.12--.13).
\end{itemize}

Over any finite set of primes, \(\sum e'_ℓ⋅\log ℓ ≤ (4f + 3)r⋅\log G_0 + 2 ≤ x_1\). So the inverse ratios have height at most \(x_1\), with multiplier \(H = 1\), as Theorem C needs. The denominator bounds also have one budget over every finite set of primes.

\textbf{The twisting theorem} (Module 1, Theorem 2, PROVED-REL on inputs A, B, C and F). Let \(R_i\) be finitely many main summands, each satisfying the main-summand conditions of Module 3 for its parameter and jump family, with bad places dividing \(ℓp_0p_1N\). For each \((ℓ, ι)\) there is one \(m\)-fold twist \(τ\) such that every power \(ξ = τ^j\), \(1 ≤ j ≤ m\), satisfies:

\begin{itemize}
\tightlist
\item
  (i) small auxiliary ramification: \(Q\) is auxiliary for the bad places (its places have prime norm, they and their conjugates avoid the bad places, and \(Q\) is disjoint from its conjugate \(\bar{Q}\)), no place of \(Q\) lies above \(ℓ\), \(ψ_ξ\), the inverse avatar of \(ξ\), is anticyclotomic with modulus \(Q\) and trivial above \(ℓ\), and \(\sum_{q∈Q} v(ψ_ξ(σ_q) − 1) ≤ e'_ℓ\) for some tame generators \(σ_q\);
\item
  (ii) short Selmer groups: for each \(j\) and each \(R_i\) there are an element \(γ\) of an inertia group at a place not dividing \(ℓ\) and a scalar \(ζ\) with \(ζ − 1\) a unit, such that over every large enough coefficient ring \(O\) some lattice model of \(ψ_ξ ⊗ R_i\) has \(γ\) acting by \(ζ\), and its Selmer module with coefficients in \(\operatorname{Frac}(O)/O\) has length at most \(e'_ℓ\), normalized so that \(O/ℓ\) has length 1. The Selmer module consists of continuous cocycles that vanish on inertia outside the places above \(ℓ\), \(M\), \(Q\) and \(\bar{Q}\), whose restrictions above \(ℓ\) obey every finitely supported relation with coefficients in \(M_n(O)\), \(n\) the rank of the lattice, that is satisfied by all integral crystalline cocycles for the lattice model, and that vanish at \(γ\) (Module 1, §§0.4--0.5; Modules 3 and 6). It is a module of cocycles, not of cohomology classes of a torsion module. Here ``crystalline above \(ℓ\)'' refers to this local condition on cocycles; it does not assert that \(ψ_ξ ⊗ R_i\) is crystalline above \(ℓ\);
\item
  (iii) small L-value ratios: for every ramified critical pair \(p\) and each sign \(s ∈ \{−1, +1\}\), \(v_ℓ(ι(\operatorname{ratio}(p, ξ, s))) ≤ e'_ℓ\), with \(v_ℓ\) normalized by \(v_ℓ(ℓ) = 1\).
\end{itemize}

One modulus is chosen for all powers by averaging over roots of unity (Theorem R). The theorem is applied to the disjoint union of two families: the rank-\(r\) rows from good eigensystems and the rank-one rows from the main pairs. So one twist serves both.

\textbf{The inputs.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1687}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3614}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1566}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3133}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Input
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A, Selmer data & Torsion levels and lattices for the main summands & Module 3 & PROVED with CITED p-adic Hodge theory \\
B, L-value systems & Stickelberger systems controlling the ratios & Module 4 & PROVED-REL on B-meas, F and CITED class field theory \\
B-meas, twist measures & \(z ≥ 2\): the Rallis identity and kernel integrality. \(z = 1\): the definite kernel and the exchange identity & Modules 14--17, 23, 27A, 28A--B & Consumers PROVED-REL; rest on leaves S1 and S2 \\
C, twist polynomials & The polynomial tests for all powers & Module 2 & PROVED with CITED Galois cohomology \\
F, avatars & Tame characters as inverse avatars & Module 4 & PROVED with CITED class field theory \\
\end{longtable}

\textbf{Rows and denominators.}

\begin{itemize}
\tightlist
\item
  \textbf{R1, rows are main summands} (Module 5, Theorem 6.1). The representation attached to a good eigenform, twisted by an avatar, satisfies the main-summand conditions of Module 3 and the trace identity. PROVED-REL on GAL (§8), the set-up facts A1--A4 (Module 22; A4 in full in Module 5, §6) and the data facts D1--D5 (Module 27A).
\item
  \textbf{R2, denominators} (Module 5, Theorem 8.3). One operator for all lift generators, built by a generic integral combination, gives the clearing bound. PROVED-REL on RIBET-OP.
\item
  \textbf{RIBET-OP} (Module 6). Ribet\textquotesingle s method for one lift generator: a congruence between the lift and the false lifts produces a Selmer class, so a short Selmer group bounds the congruence. PROVED-REL on CRYS-1, CRYS-2, ODD, HR and CITED theorems.
\item
  \textbf{CRYS-1} (Module 6). The crystalline colength is at most the sum of the dual defects. PROVED-REL on CITED local duality, the Euler characteristic and Bloch--Kato.
\item
  \textbf{CRYS-2} (Modules 7--9). The dual defects sum to at most \(r'⋅\mathrm{loc}_ℓ = 4f⋅r'⋅B_ℓ\). Four cup estimates (Module 7) rest on the frame layer (Module 8), and Module 9 assembles them over three crystalline regimes and the tame level primes. The tame case uses the inertia spectrum above \(ℓ = p_0\) or \(p_1\) (Module 29, Theorem 29.19 and Corollary 29.21).
\item
  \textbf{ODD} (Module 6). The bound for odd classes. PROVED-REL on CITED classical theorems.
\item
  \textbf{CHAIN and PATCH} (Module 13). CHAIN is PROVED by counting lattices. PATCH has its local counts and orthogonality PROVED, and its coefficient membership PROVED-REL on GAL-P and GAL-U (§8), HR and CITED commutative algebra.
\item
  \textbf{HR} (Module 22, Proposition 22.3). The integral Hecke realization. PROVED-REL on CITED theorems only.
\end{itemize}

\hypertarget{galois-representations-from-the-literature}{%
\section{8. Galois representations from the literature}\label{galois-representations-from-the-literature}}

The source builds its own Galois representations through Shimura varieties. The paper replaces that construction by published theorems, and §11 names this substitution as a priority for review. Module 29 states every clause the proof uses (GAL) and derives each one from base change, Allen\textquotesingle s theorem and standard local representation theory, including the places above the coefficient prime.

\textbf{The global theorem} (Theorem 29.4; CITED, with the assembly PROVED). Let \(F^+\) be the maximal totally real subfield of \(E\), and \(G = U(V)\) over \(F^+\), \(V = E^n\) with the form \(\sum \bar{x}_i y_i\), which is definite at every infinite place. Below, \(ı = ι^{−1}\) carries \(ℓ\)-adic coefficients to \(ℂ\), rec is the local Langlands correspondence of Harris--Taylor, and \(ε\) is the \(ℓ\)-adic cyclotomic character (not the \(ε\) of §§2--4). Let \(π\) occur in the forms of weight \(κ\). Then there is a continuous semisimple \(r: G_E → \mathrm{GL}_n(\bar{ℚ}_ℓ)\) with these properties:

\begin{itemize}
\tightlist
\item
  (a) at every split \(v = w\bar{w}\), \(ı\, \mathrm{WD}(r|_{G_{E_w}})^{F\text{-ss}} ≅ \operatorname{rec}(π_v∘ι_w^{−1} ⊗ |\det|^{(1−n)/2})\), the places above \(ℓ\) included. Here \(ı\) is the fixed isomorphism \(\bar{ℚ}_ℓ ≅ ℂ\) of the coefficients, and \(ι_w\) identifies \(U(F^+_v)\) with \(\mathrm{GL}_n(E_w)\) through the place \(w\) above \(v\); the two are different maps;
\item
  (b) at an inert \(v\) with \(π_v\) unramified, the same holds with the unramified base change, so \(r\) is unramified at \(w\) if \(w ∤ ℓ\), and crystalline at \(w\) if \(w \mid ℓ\), with an unramified Weil--Deligne parameter there (a crystalline representation can be ramified as a Galois representation: the cyclotomic character is);
\item
  (c) \(r\) is de Rham above \(ℓ\), with Hodge--Tate weights \(\{a_{τ,i} + n − i\}\) at each embedding \(τ: E → ℂ\), where \(a\) is the weight of the base change \(Π\) (Lemma 29.6; \(ε\) has weight \(−1\));
\item
  (d) \(r^c ≅ r^∨ ⊗ ε^{1−n}\).
\end{itemize}

The route has five steps:

\begin{enumerate}
\tightlist
\item
  \(E/F^+\) is unramified at the finite places, and \(G\) is quasi-split at the finite places and compact at infinity (Lemmas 29.1--29.3, PROVED).
\item
  Labesse\textquotesingle s base change applies. His Cor. 5.3 gives local base change at the split places and at the unramified inert places, and his Remarque 5.2 shows that its hypothesis \((∗)\) holds for groups compact at infinity. Guerberoff\textquotesingle s Theorem 2.2 states the strong form. Base change does not involve \(ℓ\), so it holds at every split place, including those above \(ℓ\).
\item
  Each piece of the discrete spectrum is a Speh representation (Mœglin--Waldspurger). Twisting its cuspidal support by \(|\det|^{s_i}\), \(s_i ∈ \{0, 1/2\}\), makes it polarized.
\item
  Allen\textquotesingle s Theorem 2.1.2(2)--(3) gives the Galois representations of the pieces for every \(ℓ\) and \(ι\). It needs no oddness, no splitting at \(ℓ\) and no Iwahori hypothesis.
\item
  The assembly is \(r = \bigoplus r_i ⊗ ε^{m_{i,k}}\), with integral shifts \(m_{i,k}\).
\end{enumerate}

\textbf{The clauses used.}

\begin{itemize}
\tightlist
\item
  \textbf{Global clauses.} GAL-A (the attached \(r\), unique by Chebotarev and Brauer--Nesbitt), GAL-S (spherical places) and A4 (conjugate self-duality).
\item
  \textbf{Iwahori and parahoric clauses.} GAL-I (sorted Iwahori eigencharacters), GAL-U and GAL-P are the local dictionaries that PATCH uses. The Jacquet-module steps behind GAL-I and the first proof of GAL-U are proved directly (Lemma 29.22), from the Iwahori factorization, Jacquet\textquotesingle s lemma and the admissibility of Jacquet modules, for one Hecke operator \(U_t\) that must be invertible on the \(I_1\)-fixed vectors. It is: the elementary Lemma 29.25 makes one strictly dominant operator \(U_{t_0}\) injective, multiplicativity carries the injectivity to every dominant \(U_t\), and an injective operator on a finite-dimensional space that it preserves is invertible. Earlier versions cited Vignéras\textquotesingle s theory of the pro-\(p\) Iwahori Hecke algebra for this invertibility; it is now a cross-check (v42.22). GAL-P instead uses a sorting lemma for exponents, proved in Module 29 as Lemma 29.23 by elementary means: one quadratic relation for an adjacent transposition, one injective Hecke operator, and finite-dimensional linear algebra. It does not assume that the pro-\(p\) radical of a block parahoric lies in the fixed pro-\(p\) Iwahori subgroup. The Frobenius dictionary that PATCH uses is GAL-U, and the determinant dictionary follows from GAL-P (Module 29, §7).
\item
  \textbf{GAL-L (product labels).} Lemma 29.12 shows that a product label in \(π^{K(1)}\) forces \(N = 0\), and that inertia acts through the tame characters named by the roots of \(c⋅\prod_l(X − x_l)^{t_l}\). The proof uses Moy--Prasad, Bushnell--Henniart, Zelevinsky and Shotton. The labels carry the characters \(χ_l∘\det\) on their blocks. Inertia is read at level \(d!\) for the faithful character \(T\) of the label, and empty blocks contribute nothing.
\end{itemize}

\textbf{Above the coefficient prime} (Module 29, §§11--12). The label clause is used at the chosen places above \(ℓ\) when \(ℓ = p_0\) or \(p_1\). There ``killed'' means the source\textquotesingle s period condition.

\begin{itemize}
\tightlist
\item
  \textbf{Lemma 29.14, the period dictionary.} The source\textquotesingle s potential crystallinity, periods in \(B_{\mathrm{max}}\) spanning \(B_{\mathrm{max}} ⊗ T\), is Fontaine\textquotesingle s. For inertial \(s\), a polynomial kills the linear Frobenius of \((s, 0)\) exactly when it kills \(\mathrm{WD}(ρ)(s)\). The source\textquotesingle s \(B_{\mathrm{max}}\) is Colmez\textquotesingle s. \(A_{\mathrm{inf}}[X]/(ℓX − ξ)\) has no \(ℓ\)-torsion, so it is \(A_{\mathrm{inf}}[ξ/ℓ]\), whose \(ℓ\)-adic completion is Colmez\textquotesingle s \(A_{\mathrm{max}}\). The relation \(ℓX = ξ\) fixes the action on \(X\). And \(t\) is \(μ\) times a unit, for \(ℓ = 2\) as well, so inverting \(μ\) or \(t\) gives the same ring (Module 29, §11.1). The converse direction of the dictionary uses Brinon\textquotesingle s \(D_{\mathrm{max}} = D_{\mathrm{cris}}\) and a dimension count, not regularity of \(B_{\mathrm{max}}\).
\item
  \textbf{Lemma 29.20.} The source\textquotesingle s jumps are the Hodge--Tate multiplicities at \(ι^{−1}∘g^{−1}∘e\). The proof uses Tate\textquotesingle s theorem.
\item
  \textbf{Theorem 29.16, GAL-L above \(ℓ\).} \(r\) is potentially crystalline with the jumps of \(κ\), and, at a chosen split place \(w \mid ℓ\) with the product label of GAL-L, the polynomial \(P_a\), built from the fixed faithful tame character \(T\) at the label\textquotesingle s \(d!\)-level, kills the linear period action of \((s, 0)\) for every inertial \(s\) of tame exponent \(a\) relative to \(T\).
\item
  \textbf{Theorem 29.19.} Fix the lift setting \((O, c, ϑ)\), a place \(v\) above a level prime with \(v \mid ℓ\), the closure place \(A\), the exponent \(t\) and the rank index type \(m\). For each \(s\) in the inertia group \(I_A\), one inertia spectrum \(μ_s\) serves every representation of rank \(\operatorname{card} m\) with index type \(m\) and the stated family of type polynomials, whatever its twist, jumps and level: \(μ_s\) is chosen before \(R\), \(k\), \(J\) and \(S\). The theorem does not assume \(\operatorname{card} m=\operatorname{card} r+t\). The type is the family of polynomials \(i ↦ P_{O,c,i}⋅(X − 1)^t\) over the chosen indices, where \(P_{O,c,i}\) denotes the scaled type polynomial of Module 29, a polynomial over the residue field. At a chosen place, \(μ_s\) is the multiset of images, under \(x ↦ ι(T^a(x))\), of the roots of the corresponding polynomial, with \(a\) a tame exponent of \(s\) and \(T\) the fixed faithful character; at a non-chosen place, use the conjugate chosen place and the conjugate of the inverse element. The polynomial \(\prod_{y∈μ_s}(X − y)\) kills the period action of \((s, 0)\). This is the order of quantifiers that Module 9 needs; it is not uniformity over all data, ranks and places.
\item
  \textbf{Corollary 29.21.} Inertia acts on the Weil--Deligne representation through a finite group, so in characteristic 0 each inertial \(s\) acts semisimply there; this is the linear action on the periods that the source\textquotesingle s polynomials kill. So every polynomial vanishing on \(μ_s\) kills the period action of \((s, 0)\), not necessarily \(R(s)\) itself; this gives the tame type that CRYS-2 uses, which also needs the bounded root orders and \(\operatorname{card} μ_s = \operatorname{card} r + t\) with \(t\) at most the bound fixed in the data.
\end{itemize}

\textbf{Status.} The global theorem is CITED. The normalizations (Hecke polynomials, Hodge--Tate weights, attachment, conjugate self-duality) are PROVED. The local clauses GAL-I and GAL-U are PROVED-REL on cited local theory. GAL-P is PROVED-REL on GAL-I and on two standard facts about forms on a definite unitary group, which Module 29 proves: the Petersson product, by averaging a Hermitian form over the compact group \(G(F^+ ⊗ ℝ)\), and finite dimension at a fixed level, from Borel\textquotesingle s finiteness theorem (CITED: {[}Bor63, Thm 5.1{]}) together with the finiteness of the stabilizers, proved separately. Its local sorting lemma is PROVED (Lemma 29.23). Above \(ℓ\), C13 and C13b are PROVED-REL. Labesse\textquotesingle s Cor. 5.3 and Remarque 5.2 were read in the text posted with the published volume. The readings and repairs behind these statuses are recorded in Research Notes 31--41.

\hypertarget{status-what-is-proved-what-is-cited-what-remains}{%
\section{9. Status: what is proved, what is cited, what remains}\label{status-what-is-proved-what-is-cited-what-remains}}

The outer chain (§§2--5) and the regular family (§§7--8) are proved relative to cited theorems and to the deep inputs listed below. This account is therefore not yet a certified proof: its deep inputs still await a specialist\textquotesingle s check. The formal Lean proof at commit 72fead1 has been rebuilt independently. Andrew Sutherland reports that both editions build with Lean 4.35.0 and Mathlib 56a00585, that every module replays through Lean\textquotesingle s checker, and that all five main theorems use only propext, Classical.choice and Quot.sound. Carlos Toledo\textquotesingle s open audit reports that both editions build from source and that the five theorems use only those three axioms, and it records a fresh replay of the readable edition through Lean\textquotesingle s kernel (References). These runs check the formal statements, not this account\textquotesingle s prose. Supplement B records the checkers, audit history and dependencies.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3191}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5319}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1489}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Zeros on the line; GRH in half-plane form & PROVED-REL on the criterion and the one-sided bound; CITED functional equation and nonvanishing on \(\operatorname{Re} s ≥ 1\) & §2; Module 10 \\
Criterion, transform of the remainder, choice of \(d\) & PROVED-REL on CITED classical theorems; zero density proved in Module 11 & §2; Modules 10--11 \\
One-sided bound and two-scale identity & Identity PROVED; bound PROVED-REL on the main inequality, DATA and the CITED prime number theorem & §§3--4 \\
Main inequality & PROVED-REL on Theorems A, B and C; its nine numerical steps PROVED & §4 \\
Theorem C & PROVED-REL on the twisted-lattice inequality (PROVED, with the two conditions of §5), AUX, RF, L7 and DATA & §5 \\
Theorems A and B & Consumers PROVED-REL; Theorem 21.1 assembled from named per-prime estimates (Module 33); cores translated (Reported) & §6 \\
Regular family & PROVED-REL on CITED theorems and Modules 1--9, 13, 22; B-meas rests on leaves S1 and S2 & §7 \\
GAL & CITED global theorem; local clauses PROVED-REL; above \(ℓ\) PROVED-REL (C13 and C13b) & §8; Module 29 \\
DATA & PROVED-REL on CITED Siegel--Walfisz, class numbers and two squares & §3; Module 12 \\
\end{longtable}

\textbf{What remains.} Supplement B reconciles the earlier registers with the dependencies of Supplement A. The following list summarizes the position of the mathematical exposition.

\begin{enumerate}
\tightlist
\item
  \textbf{Source-original leaves S1--S8.} These are the exchange identity; the vacuum expansion and CM jets; the L7 gluing; the chain and single-lift global norms with the inverse Hecke-ratio heights; the AUX branching and kernel estimates; the cores of Theorems B and A; and the Weil-representation estimates. Each is translated in full in the task pack, now arranged as the classical proof library (Supplement C), and accepted by AI readers (Reported). Their contracts with the modules were checked (Research Note 33): all 17,317 input locators of the task pack open at the pin; every input of the S1--S8 tasks, the top task L7-09 and the data task DA-01 resolves to a PROVED item, except 29 lemmas, of which Module 1 proves one (the regular family) and Module 31 the other 28; and all 296 module citations of task items were checked against the items. The 35 inputs used only by the infrastructure tasks have prose proofs in Module 32 (PROVED-REL on named inputs). The roughly 16,000 prose restatements inside the task input lists were not compared one by one with the items they restate. These are checks of locators and of stated contracts, not a proof that every dependency is closed, and these leaves are where expert reading is most needed.
\item
  \textbf{Citation leaves C10--C12.} Each has a proof in the task pack (Reported), with its hypotheses stated: convergent Siegel--Weil (SW-02.63), Harish-Chandra\textquotesingle s formal degree in the source\textquotesingle s Haar measure (IN-09.443, with TB-20.100--101), and the Chowla--Selberg formula in the normalization of Module 27A (CM-01.122, with VA-05.80 and \(c_1 = −1 − c_{\mathrm{CS}}\)). The rank-one constant of Proposition 14.12 carries the source\textquotesingle s signed Euler product, which equals \(ζ_{F^+}(2z)\) when \(E/F^+\) is unramified at every finite place, as it is for the field of the data (Lemma 29.1).
\item
  \textbf{Definition leaves D1--D3.} Module 30 fixes the data identities, one measure on each group (class sums against the quotient integral; no Tamagawa measure is needed) and the theta, cone, Tate and \(L_*\) conventions. D1 is closed, with \(q_2 ≤ b^{1/2}\) PROVED from the data fields. D2 and D3 are closed as conventions for their named consumers, which is not a check of every transport of measure.
\item
  \textbf{GAL.} The global theorem is CITED and the local clauses are PROVED-REL (§8). The sorting lemma behind GAL-P is proved in prose (Module 29, Lemma 29.23); the invertibility of the Hecke operator behind GAL-I follows from the elementary Lemma 29.25, with Vignéras\textquotesingle s theorem as a cross-check (v42.22); and GAL-P\textquotesingle s two standard facts about forms on the definite group rest on Borel\textquotesingle s Theorem 5.1 (finitely many double cosets), CITED, with the averaging and the finite stabilizers proved in Module 29, §7 (v42.222).
\item
  \textbf{Citations checked.} Fontaine\textquotesingle s printed locators are confirmed. Labesse\textquotesingle s Remarque 5.2 and Cor. 5.3 were read in the text posted with the published volume (text extraction; the printed pages were not compared). Borel\textquotesingle s Theorem 5.1 was read in the scan of the article posted by numdam (v42.222). Bushnell--Kutzko 1998 serves only as a cross-reference.
\item
  \textbf{Corrections in versions 42.1 and 42.2.} Reviews after the release found errors and imprecisions in Supplement A (Modules 1, 10, 15, 22 and 23) and in the definition of the Selmer module in §7(ii). They are corrected, mostly with the source\textquotesingle s own arguments from the library. Proposition 23.3 is now PROVED-REL, on the support lemma, and Proposition 23.8 is PROVED-REL where it was RETAINED. Module 34 now names the library items that supply each obligation. Version 42.2 states the conditions of the split tame characters of the exchange theorem (Module 17), details the transported frame in the proof of Proposition 23.3, corrects the condition under which \(χ_d\) is the character of \(ℚ(\sqrt{−d})\) in Lemma 10.8, and aligns statuses and references across Modules 1, 15, 22, 23, 26A and 34; it also repairs the item index of the classical proof library. The status of Hypothesis 2.1 is unchanged (CHANGES.md).
\item
  \textbf{Open review.} This first edition is a candidate for open review. To our knowledge no specialist has refereed this reconstruction. Every item above, and the account as a whole, awaits that reading, and we invite it.
\end{enumerate}

\textbf{The six obligations of Hypothesis 2.1.} Module 34 of Supplement A traces one family through Theorems A, B and C in the order in which the source makes its choices, and shows where the remainder enters the displayed deductions without assuming the target bound. It also proves a weaker class count sufficient for Appendix F.1 and the integrality of the two conjugate pairings of Appendix B. What remains open there is the following.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3696}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2609}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3696}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Obligation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Needed for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Supplied in the source by
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
O1. The common-chain norm budget & Theorem A, the size of short forms & the size estimates (leaves S2, S7 and S8) \\
O2. Local divisibility at every prime & Theorem A, size and index & the per-prime estimates listed in Module 33 (leaf S7) \\
O3. The two moments & Theorem B & the filling theorem (leaf S6) \\
O4. Exchange and normalization & the main term shared by Theorems A and C & the seesaw identity and the period (leaves S1, S2 and S7; C12) \\
O5. Twists, auxiliary forms and heights & Theorem C & the regular family and height/\allowbreak{}auxiliary estimates (leaves S3, S4 and S5) \\
O6. Interfaces with the literature & the regular family & GAL, the Weil-representation bounds and CRYS (Module 29; S8; C10 and C11) \\
\end{longtable}

Module 34 groups the inputs by the steps that depend on them and points to their hypotheses and estimates.

\hypertarget{map-of-the-proof}{%
\section{10. Map of the proof}\label{map-of-the-proof}}

The table connects this account to Supplement A. Each module retains its original number. Supplement B gives the corresponding declarations and the evidence for the status of each input.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Modules
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Task-pack translations
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Riemann Hypothesis & 10 §1 & --- \\
Zeros on the line; GRH & 10 §§1--2 & --- \\
Criterion; transform & 10 §§3--4 & --- \\
Choice of \(d\); zero density & 10 §5; 11 & --- \\
One-sided bound; two scales & 10 §§6--7 & --- \\
Main inequality & 10 §8 & --- \\
Theorem C & 10 §9; 14; 18; 19; 24A & L7-01--09; AUX-01--03 \\
Theorem A & 14; 21; 25A--27A; 33 & TA-01--12; VA-01--06 \\
Theorem B & 14; 20; 22; 26A--27A & TB-01--20 \\
Exchange, vacuum, CM curve & 15--17; 22; 23; 27A; 28A--B & EX-01--03; CM-01--04; SW-01--08; W-01--13 \\
Regular family & 1 §5, with 5, 6 and 13 & --- \\
Twisting theorem; inputs A, B, C, F & 1--4; 14--17 & --- \\
Rows and denominators & 5; 22 & --- \\
RIBET-OP, CRYS-1, ODD & 6 & --- \\
CRYS-2 & 7--9 & --- \\
CHAIN (Module 13, §2); PATCH (§3, Theorem 13.14) & 13 & --- \\
GAL & 29 & C-01 \\
DATA & 12 & DA-01 \\
Foundations & 30, 32 & IN-01--20; C-02--04 \\
\end{longtable}

\textbf{Modules 30--32.} Module 30 (foundations: data identities, measures, conventions) serves every section. Module 31 proves the 28 inputs of the S1--S8, L7-09 and DA-01 tasks that no task translated, relative to the libraries it cites. Module 32 (GPT bot) gives prose proofs of the 35 inputs used only by the infrastructure tasks. The row CHAIN, PATCH covers two separate steps: the spherical-chain lemma anchors CHAIN, while PATCH\textquotesingle s coefficient membership rests on GAL-P and GAL-U (§8). The map is a selected route, not an exhaustive dependency graph. Module 34 traces the order of choices through Theorems A, B and C and states the six open obligations of §9.

\textbf{Reading order.}

\begin{enumerate}
\tightlist
\item
  Module 12 and DA-01 (the data).
\item
  Modules 1--9, 13 and 29 (the congruences).
\item
  The foundations, as needed: IN, W, CM, VA, EX and SW.
\item
  AUX and L7 (Theorem C), TB (Theorem B) and TA (Theorem A).
\item
  §§2--5 of this account.
\end{enumerate}

Supplement B records the checks, historical notes and detailed correspondence for this route.

\hypertarget{conclusion-and-discussion}{%
\section{11. Conclusion and discussion}\label{conclusion-and-discussion}}

\textbf{What the reconstruction establishes.} Relative to the inputs listed in §9, the comparison in §§4--6 explains why a one-sided estimate suffices. By Hadamard's inequality, the Gram determinant of the lifted family is at most \(e^c\), and so is that of every conjugate. Theorem C gives \(d_T(h − 3ℰ) ≤ c + 2δ_I\), with the index allowance \(2δ_I\) included. The two estimates use different dimensions. The inequality \(n ≤ d_T\) and the sign of \(h\) are what allow the common leading contribution to be discarded. The remaining estimate has the square-root scale, up to the stated \(ε\)-loss, that the GRH criterion of §2 needs to reach every \(β > 1/2\).

\textbf{What the checks establish.} This reconstruction claims no independent proof of the theorem. It identifies the inputs to the argument and where each is used. The public Lean checks apply to the formal statements. The locator checks and numerical tests help readers trace the prose and detect particular errors. They do not establish that every dependency is closed, and they are not peer review.

A particular objective of this reconstruction is to expose the compatibility conditions on which the determinant argument depends. The supporting arguments distinguish deductions established in classical mathematical language from the deeper arithmetic estimates they require. The accompanying concordance enables those estimates to be traced to their formal counterparts, while identifying precisely where independent mathematical scrutiny is still needed.

A separate round-trip formal-verification experiment (Supplement E in the Research package) tests the conditional reasoning of this reconstruction from its written mathematics. We invite the mathematical and formal-verification communities to extend that experiment and investigate the remaining obligations.

\textbf{Where expert review matters most.} For one concrete place to start, take a family from Theorem A and follow it through the dimension estimate of Theorem B into Theorem C. Can the same family be used at every required conjugate and prime with precisely the stated index allowance? The exchange identity, the height bounds and the normalization of the lifts are the points at which to check the calculations against the source.

The order of choices matters. Fix the maps and the metric independently of the desired prime estimate. Choose the short vectors with their preimages and complete them once. Use that same completion at every coefficient place, with the twist allowed there. Appendix G of Supplement A gives a counterexample showing why prescribing the main term and the dimension alone cannot enforce this order. Module 34 of Supplement A traces these dependencies. The source supplies twists independently of the family, so they may be fixed in advance.

A second priority is §8. Module 29 replaces the formal Galois construction with an argument from the literature. Reviewers should compare each local conclusion, especially above \(ℓ\), with the exact hypothesis used downstream. Section 9 records the status of the eight translated components S1--S8. Section 10 locates the supporting arguments.

\textbf{An open question about the method.} The estimates used here allow roughly \(\sqrt{x}\) lifts. They do not show that every version of the method must stop there. Could one improve the bounds for the inverse Hecke ratios, the level and the lift volumes simultaneously? That question concerns the reach of the method beyond the theorem reconstructed here.

\hypertarget{references}{%
\section{References}\label{references}}

This account translates one pinned body of Lean code and cites the published works below. Each literature entry says what is used here and how far it was checked, and gives the theorem or page where a specific place is used. Short keys in the modules, such as {[}All16{]} or {[}BK98{]}, refer to these entries.

\hypertarget{the-formal-proof-and-its-software}{%
\subsection{The formal proof and its software}\label{the-formal-proof-and-its-software}}

\begin{enumerate}
\tightlist
\item
  L. Sernau, with colleagues at Anthropic and Claude, \emph{GRH: a Lean 4 proof of the Generalized Riemann Hypothesis for Dirichlet L-functions (readable edition)}, GitHub repository \href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207}{lsernau/\allowbreak{}grh-lean}, commit 72fead102f663d5c7a407964a13dc0cf9d977207 (25 November 2026), folder \texttt{grh/\allowbreak{}}. Apache License 2.0, copyright 2026 Anthropic, PBC.

  \begin{itemize}
  \tightlist
  \item
    It is a rewriting of Levent Alpöge\textquotesingle s Lean proof. The final theorem is \texttt{riemannHypothesis}, Main.lean:5.
  \item
    Size at the pin: 477,151 lines of Lean in \texttt{grh/\allowbreak{}} and 112,854 in \texttt{grh-compact/\allowbreak{}} (wc -l). The root README gives about 300,000 and about 76,000.
  \item
    The root README states that the proof uses only the axioms propext, Classical.choice and Quot.sound, that it has passed machine checks only, that no mathematician has read it through, and that no paper comes with it.
  \item
    It is built with \texttt{lake\ exe\ cache\ get}, \texttt{lake\ build} and \texttt{lake\ env\ lean\ scripts/\allowbreak{}PrintAxioms.\allowbreak{}lean}.
  \item
    The package\textquotesingle s \texttt{tools/\allowbreak{}lean\_\allowbreak{}build/\allowbreak{}} folder has a script and a GitHub Actions workflow that run these commands at the pin and check the build log for reported uses of \texttt{sorry} and inspect the axiom reports for the five named theorems. Sutherland\textquotesingle s and Toledo\textquotesingle s public builds (below) are the independent checks on which this account relies. Toledo measured roughly 10 GiB at peak for the readable build. The repository gives a 24 GB reference configuration.
  \item
    Its own \texttt{grh/\allowbreak{}REFERENCES.\allowbreak{}md} lists 228 citation records by verification status. In 66 cases the location was compared and confirmed, in 35 it was confirmed secondhand, in 119 the work was found without a location and in 8 no location was given and no comparison was made. \texttt{grh/\allowbreak{}ATTRIBUTION.\allowbreak{}md} lists the declarations adapted from Mathlib.
  \end{itemize}
\item
  L. Alpöge, with Claude: the proof on which the repository is based, \href{https://alpo.ge/remark.pdf}{alpo.ge/\allowbreak{}remark.pdf} (announced 20 November 2026), as linked from the repository\textquotesingle s README. Its opening, which announces the proof, was checked for this edition; the rest was not read for this account.
\item
  Lean FRO and Mathlib Initiative, \emph{Lean verification of the Riemann Hypothesis}, joint statement, 21 November 2026, \url{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}. It concerns Alpöge\textquotesingle s original archive.
\item
  A. Sutherland, verification of the shorter Lean proof of RH and GRH, \url{https://math.mit.edu/~drew/shortgrh/} (last updated 27 November 2026). Both grh-lean editions at commit 72fead1 build with Lean 4.35.0 and Mathlib 56a00585. The five theorems use only propext, Classical.choice and Quot.sound, every module replays through Lean\textquotesingle s checker, and the page reports runs of external checkers. It is one of the two independent builds this account relies on; neither was repeated here.
\item
  C. Toledo, independent open audit of the grh-lean release, \url{https://carlostoledo.co/grh-lean/} (26 November 2026; run tzj3kmtfk6flzc). Both editions at commit 72fead1 were built from source with Lean 4.35.0 and Mathlib 56a00585, using only Mathlib\textquotesingle s official cache: the readable edition\textquotesingle s 803 modules in about 21 minutes, the compact edition\textquotesingle s 794 in about 26. The five theorems use only propext, Classical.choice and Quot.sound, and \texttt{leanchecker\ -\/\allowbreak{}-fresh} replayed the readable edition through Lean\textquotesingle s kernel. The page lists its own limits and says that no person read the mathematics. The run\textquotesingle s full published directory (GitHub snapshot ee1ee0e of cert-machine) is kept in the package, under archive/\allowbreak{}01\_\allowbreak{}Readable\_\allowbreak{}Proof\_\allowbreak{}Development/\allowbreak{}Provenance\_\allowbreak{}Records/\allowbreak{}intake\_\allowbreak{}2026-12-11\_\allowbreak{}external\_\allowbreak{}lean\_\allowbreak{}evidence/, with Toledo\textquotesingle s MIT license (LICENSES/\allowbreak{}MIT-cert-machine.txt). Of the 358 files in its checksum list, 357 match; the exception is the timing log, which changed after the list was made.
\item
  The mathlib Community, The Lean mathematical library, in: \emph{Proc. 9th ACM SIGPLAN Int. Conf. on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381. Pinned at commit 56a005855ea17e0b0958f73ec801ae140b0a1679.
\item
  L. de Moura, S. Ullrich, The Lean 4 theorem prover and programming language, in: \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635. Toolchain leanprover/\allowbreak{}lean4:v4.35.0.
\item
  Build dependencies pinned in \texttt{grh/\allowbreak{}lake-manifest.\allowbreak{}json}, under Apache 2.0: batteries 66e46918, aesop 4a174c49, Qq (quote4) dce0ad79, ProofWidgets4 df72b022, import-graph a41f0e9a, LeanSearchClient d6b4c7be and plausible dfa4f381. Under the MIT license: lean4-cli c24fe607.
\end{enumerate}

\hypertarget{other-readable-accounts-of-the-proof}{%
\subsection{Other readable accounts of the proof}\label{other-readable-accounts-of-the-proof}}

\begin{enumerate}
\tightlist
\item
  M. O. Rubinstein, \emph{An Outline of the Shortened Proof of the Riemann Hypothesis}, version 1.5.15 (11 December 2026), \url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/rh-outline.pdf}. A study-guide outline of the same shortened Lean proof. Its §10 explains the square-root scale as a gain linear in \(m\) against costs quadratic in \(m\). Theorems A, B and C are not proved in it.
\item
  M. Simkin, \emph{GRH-Prose-Sernau}, \url{https://github.com/simsim314/GRH-Prose-Sernau}. A prose edition of the same grh-lean commit, 72fead1, in five tomes of about 2,700 pages in all, as PDF and LaTeX under the MIT license. Its README, as checked in December 2026, describes the independent review of the prose, the citations and the dependency audit as ongoing.
\item
  Y. Li, \emph{dirichlet-grh-exposition}, \url{https://github.com/yutianlee/dirichlet-grh-exposition}. An exposition of Alpöge\textquotesingle s argument for GRH for Dirichlet L-functions, about 660 pages, as PDF and LaTeX, first posted at the end of November 2026. Its README says that nearly all of its written proofs end with a reference to the corresponding Lean code or formal result.
\item
  J. Adriazola, \emph{RH-Alpoge-Reconstruction}, \url{https://github.com/jimjamzola/RH-Alpoge-Reconstruction}. A collection of mathematical reconstructions of Alpöge\textquotesingle s argument, with supporting dependency maps and audit reports.
\item
  \emph{rh-lean-roadmap}, \url{https://rh-lean-roadmap.github.io/rh-lean-roadmap/} (version 45 on Zenodo, 28 November 2026). An exposition of the original archive, with a roadmap, a reading guide in English and Chinese, a non-technical version, and an index from statements to Lean declarations.
\item
  B. Liu, \emph{On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet L-Functions}, Hexagon preprint hexagon:2611.01218v1 (November 2026), \url{https://hexagonmath.org/2611.01218v1}. A related reconstruction, which follows Sernau\textquotesingle s shorter arrangement of Alpöge\textquotesingle s construction. A revised version is on arXiv as arXiv:2611.38136 (v1 27 November 2026; v2 1 December 2026), \url{https://arxiv.org/abs/2611.38136}.
\item
  J. Wang, \emph{From Lean to a Natural-Language Proof of the Riemann Hypothesis: A Multi-Agent AI Approach Using a Proof Dependency Graph}, Hexagon preprint hexagon:2611.01238v2 (November 2026), \url{https://hexagonmath.org/2611.01238v2}. A related reconstruction, in natural language, of Alpöge\textquotesingle s formal argument for the Riemann Hypothesis, made with a multi-agent AI system guided by a proof dependency graph.
\item
  W. D. Banks, \emph{The Alpöge-Claude proof of the Riemann hypothesis}, arXiv:2612.09198v1 (5 December 2026), \url{https://arxiv.org/abs/2612.09198}. An exposition of the proof, 39 pages.
\item
  O. Holtz, \emph{The Riemann Hypothesis for humans}, arXiv:2612.03144v1 (submitted 2 December 2026), \url{https://arxiv.org/abs/2612.03144}. An exposition. Its abstract states that the arithmetic bound for its signed finite-place contribution is not derived there.
\item
  V. Liu, \emph{The Rhythm of Primes: On the Formally Verified Proof of the Generalized Riemann Hypothesis for Dirichlet L-functions}, Hexagon preprint hexagon:2611.01236v1 (28 November 2026), \url{https://hexagonmath.org/2611.01236v1}. An exposition of the formally verified proof, 496 pages.
\item
  P. D. Nelson, \emph{GRH via exercises}, \url{https://ultronozm.github.io/grh-workbook/grh.html} (version of 15 December 2026). A workbook that develops the proof through sequences of exercises.
\item
  J. Brox, \emph{GRH\_\allowbreak{}distillation}, \url{https://github.com/JoseBrox/GRH_distillation} (read at commit 16b62f1, 29 November 2026). A working repository that seeks a shorter conventional proof; its README calls the reconstruction incomplete. Module 34 of Supplement A adopts its class-count lemma after checking it.
\end{enumerate}

\hypertarget{analytic-number-theory-24}{%
\subsection{Analytic number theory (§§2--4)}\label{analytic-number-theory-24}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3171}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2927}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
B. Riemann, Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse, Monatsber. Königl. Preuss. Akad. Wiss. Berlin, Nov. 1859, 671--680 & The hypothesis & --- \\
D. Platt and T. Trudgian, \emph{The Riemann hypothesis is true up to} \(3⋅10^{12}\), Bull. London Math. Soc. 53 (2021), 792--797, \href{https://arxiv.org/abs/2004.09765}{arXiv:2004.09765} & Theorem 1 and §2. Numerical verification and computing time & Checked against the preprint \\
L. Schoenfeld, Sharper bounds for the Chebyshev functions \(θ(x)\) and \(ψ(x)\). II, Math. Comp. 30 (1976), 337--360, DOI 10.1090/\allowbreak{}S0025-5718-1976-0457374-X; corrigendum, ibid., 900 & Under RH, \(\lvert ψ(x) − x\rvert < \sqrt{x}(\log x)^2/(8π)\) for \(x > 73.2\): Thm 10, (6.2). The trillion example of the section for everyone & Cited by GPT bot (v42.2 readback); statement read in a text copy of the article (v42.22). The value at \(x = 10^{12}\), about 30.38 million, is recomputed by the lab (ARI.05) \\
H. Davenport, \emph{Multiplicative Number Theory}, 3rd ed., rev. H. L. Montgomery, Grad. Texts in Math. 74, Springer, 2000 & L-functions, functional equation, \(−L'/L\), nonvanishing on \(\operatorname{Re} s ≥ 1\) (chs. 1, 4, 9, 14); prime number theorem in progressions (ch. 20) & Standard; chapter numbers not re-read. Source REFERENCES: place confirmed \\
H. L. Montgomery, R. C. Vaughan, \emph{Multiplicative Number Theory I. Classical Theory}, Cambridge Stud. Adv. Math. 97, Cambridge Univ. Press, 2007 & Prime number theorem for a fixed modulus, exceptional zero (§11.3) & Standard. Source REFERENCES: place confirmed \\
E. Landau, Über einen Satz von Tschebyschef, Math. Ann. 61 (1905), 527--550 & Landau\textquotesingle s lemma (§2) & Standard \\
D. V. Widder, \emph{The Laplace Transform}, Princeton Univ. Press, 1941 & Landau\textquotesingle s lemma for Laplace transforms (ch. II, Thm 5b) & Locator as used in Module 10 \\
C. L. Siegel, Über die Classenzahl quadratischer Zahlkörper, Acta Arith. 1 (1935), 83--86; A. Walfisz, Zur additiven Zahlentheorie II, Math. Z. 40 (1936), 592--607 & Siegel--Walfisz: primes in short windows for the data (§3) & Standard \\
F. A. Behrend, On sets of integers which contain no three terms in arithmetical progression, Proc. Nat. Acad. Sci. USA 32 (1946), 331--332 & Behrend sets in the data (§3) & Standard \\
G. Pólya (1918); I. M. Vinogradov (1918) & The Pólya--Vinogradov inequality in the zero-density estimate (Module 11) & Standard \\
M. Jutila, On mean values of Dirichlet polynomials with real characters, Acta Arith. 27 (1975); D. R. Heath-Brown, A mean value estimate for real character sums, Acta Arith. 72 (1995) & Cross-checks for the zero-density estimate & Not used in the proof \\
\end{longtable}

\hypertarget{automorphic-forms-and-galois-representations-8}{%
\subsection{Automorphic forms and Galois representations (§8)}\label{automorphic-forms-and-galois-representations-8}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3171}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2927}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
P. B. Allen, Deformations of polarized automorphic Galois representations and adjoint Selmer groups, Duke Math. J. 165 (2016), 2407--2460; arXiv:1411.7661 & Galois representations of the polarized pieces for every \(ℓ\): Thm 2.1.2(2)--(3); §2.1.1; §1.1.6 & Read by Claude; confirmed by GPT \\
J.-P. Labesse, Changement de base CM et séries discrètes, in: \emph{On the Stabilization of the Trace Formula}, Int. Press, 2011, 429--470 & Base change: Cor. 5.3, in the strong form of Guerberoff\textquotesingle s Thm 2.2. Thm 5.4 (descent, multiplicity one) is not used & v38: Remarque 5.2 (p. 42) and Cor. 5.3 (pp. 43--44) read by Claude in the text posted with the published volume (imj-prg.fr/\allowbreak{}fa/\allowbreak{}bpFiles/\allowbreak{}Labesse2.pdf; text extraction; printed pages not compared). GPT bot (v38 readback) read the author draft, webusers.imj-prg.fr/\allowbreak{}\textasciitilde michael.harris/\allowbreak{}CBCM.pdf, pp. 42--45, and confirms Rem. 5.2 and Cor. 5.3; the posted link did not open for it. v37: Cor. 5.3 and Thm 5.4 read in the author draft by both v36 readers (Grok chat and GPT bot). Source REFERENCES confirms a different use (Thms 5.4--5.5, TraceComparison) \\
L. Guerberoff, Modularity lifting theorems for Galois representations of unitary type, Compositio Math. 147 (2011), 1022--1058; arXiv:0906.4189 & Strong base change at split and spherical inert places: Thm 2.2, §2.4, Remark 1 & Read; confirmed by GPT (arXiv, p. 17) \\
C. Mœglin, J.-L. Waldspurger, Le spectre résiduel de GL(n), Ann. Sci. ÉNS 22 (1989), 605--674 & The discrete spectrum of \(\mathrm{GL}_m\) is Speh & Standard \\
T. Barnet-Lamb, T. Gee, D. Geraghty, R. Taylor, Potential automorphy and change of weight, Ann. of Math. 179 (2014), 501--609 & Conventions (§1); Thm 2.1.1, which underlies Allen & Read \\
A. Caraiani, Local--global compatibility and the action of monodromy on nearby cycles, Duke Math. J. 161 (2012), 2311--2413; Monodromy and local--global compatibility for \(l = p\), Algebra Number Theory 8 (2014), 1597--1646 & Background for Allen\textquotesingle s theorem (Thm 1.1 of each) & Statements read \\
M. Harris, R. Taylor, \emph{The Geometry and Cohomology of Some Simple Shimura Varieties}, Ann. of Math. Stud. 151, Princeton Univ. Press, 2001 & The local Langlands correspondence and its compatibilities (§VII.2) & Standard \\
L. Clozel, M. Harris, R. Taylor, Automorphy for some \(ℓ\)-adic lifts of automorphic mod \(ℓ\) Galois representations, Publ. Math. IHÉS 108 (2008), 1--181 & Semisimplicity of the forms (Prop. 3.3.2) & Through Allen. Source REFERENCES: place confirmed \\
J. Thorne, On the automorphy of \(ℓ\)-adic Galois representations with small residual image, J. Inst. Math. Jussieu 11 (2012), 855--920 & Cross-check (Thm 6.5) & Read \\
S. W. Shin, Galois representations arising from some compact Shimura varieties, Ann. of Math. 173 (2011), 1645--1741; G. Chenevier, M. Harris, Construction of automorphic Galois representations II, Cambridge J. Math. 1 (2013), 53--73 & The construction that the source\textquotesingle s own library replaces & Context only \\
B. H. Gross, Algebraic modular forms, Israel J. Math. 113 (1999), 61--93 & Algebraic forms on definite groups (Prop. 8.3; Module 22) & Source REFERENCES: place confirmed at second hand \\
A. Borel, Some finiteness properties of adele groups over number fields, Publ. Math. IHÉS 16 (1963), 5--30 & Thm 5.1 (§5, p. 19): finitely many double cosets of the adele group modulo the integral adeles and the rational points; with a finite-index step, \(G(F^+)\backslash G(\ensuremath{\mathbb{A}}_f)/K\) is finite for every compact open \(K\) (GAL-P; Module 29, §7) & Theorem 5.1, with the definitions of §1.2 and the remark of §1.11, read in the numdam scan of the article (v42.222); the source proves the case used from cocompactness \\
\end{longtable}

\hypertarget{local-representation-theory-8-lemmas-29.929.12}{%
\subsection{Local representation theory (§8: Lemmas 29.9--29.12)}\label{local-representation-theory-8-lemmas-29.929.12}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3171}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2927}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
I. N. Bernstein, A. V. Zelevinsky, Induced representations of reductive p-adic groups I, Ann. Sci. ÉNS 10 (1977), 441--472 & Geometric lemma; irreducibility of unitary induction; Jacquet modules of admissible representations are admissible (Lemma 29.22) & Standard \\
C. J. Bushnell, P. C. Kutzko, Smooth representations of reductive p-adic groups: structure theory via types, Proc. London Math. Soc. 77 (1998), 582--634 & Covers: (8.1), (8.3); Jacquet modules of covers, Thm 7.9(iii). A cross-reference since v37: Lemma 29.22 proves the step used & (8.1), (8.3) through a citing paper; Thm 7.9(iii) through Bakić--Savin; the original could not be opened by either v36 reader (Grok chat, GPT bot); the user reports copies online (v38, not used) \\
C. J. Bushnell, P. C. Kutzko, Semisimple types in \(\mathrm{GL}_n\), Compositio Math. 119 (1999), 53--97 & The cover criterion: Introduction §2 (p. 55) and §3.9 (p. 74) & As reported (C-01 v2; GPT) \\
P. Bakić, G. Savin, The Gelfand--Graev representation of classical groups in terms of Hecke algebras, Canad. J. Math. 75 (2023), 1343--1368 & Restatement of BK98, Thm 7.9(iii): Lemma A.2 & As reported (C-01 v2; GPT) \\
M.-F. Vignéras, Pro-p-Iwahori Hecke ring and supersingular \(\bar{F}_p\)-representations, Math. Ann. 331 (2005), 523--556 & Invertible double-coset operators: §1.3, Thm 1(1), Cor. 1(2). A cross-check since v42.22: hypothesis (T) of Lemma 29.22 now follows from the elementary Lemma 29.25 & Checked by GPT bot (v38 readback) in the author\textquotesingle s corrected copy, perso.imj-prg.fr/\allowbreak{}wp-content/\allowbreak{}uploads/\allowbreak{}vigneras-pub/\allowbreak{}mathannalen2.pdf, PDF p. 5: Thm 1(1), length-additive multiplication, and Cor. 1(2), invertibility after inverting \(q\). The typed-corner step is a separate argument (Module 29, Lemma 29.11), which GPT bot also checked \\
A. Moy, G. Prasad, Jacquet functors and unrefined minimal K-types, Comment. Math. Helv. 71 (1996), 98--121 & Depth of subquotients: Thm 5.2(1), pp. 110--111 & Read by GPT \\
L. Morris, Level zero G-types, Compositio Math. 118 (1999), 135--157 & Depth-zero types: Thms 4.5, 4.8 & As reported; not needed by the proof \\
C. J. Bushnell, G. Henniart, The essentially tame local Langlands correspondence, I, J. Amer. Math. Soc. 18 (2005), 685--710 & Depth-zero supercuspidals: §2.2, (2.2.1), Prop. 2.2 & Confirmed by GPT \\
C. J. Bushnell, G. Henniart, To an effective local Langlands correspondence, Mem. Amer. Math. Soc. 231 (2014), no. 1087 & The parameter of a depth-zero supercuspidal: §§3.5, 7.5, (7.5.1) & As reported (C-01 v2) \\
A. V. Zelevinsky, Induced representations of reductive p-adic groups II, Ann. Sci. ÉNS 13 (1980), 165--210 & Props. 8.5--8.6, pp. 196--197 & Confirmed by GPT and Grok \\
A. V. Zelevinsky, \emph{Representations of Finite Classical Groups: A Hopf Algebra Approach}, Lecture Notes in Math. 869, Springer, 1981; J. Shotton, The Breuil--Mézard conjecture when \(l ≠ p\), Duke Math. J. 167 (2018); arXiv:1608.01784 & The Harish-Chandra ring as a tensor product: Shotton, Prop. 6.9 (arXiv v2, p. 37) & Confirmed by GPT and Grok \\
J. A. Green, The characters of the finite general linear groups, Trans. Amer. Math. Soc. 80 (1955), 402--447; P. Deligne, G. Lusztig, Representations of reductive groups over finite fields, Ann. of Math. 103 (1976), 103--161 & Green\textquotesingle s labelling of cuspidal characters (Thms 12--14) & As reported (C-01, C-02). Source REFERENCES: Green, place confirmed \\
P. Cartier, Representations of p-adic groups: a survey, Proc. Sympos. Pure Math. 33, Part 1, Amer. Math. Soc., 1979, 111--155; B. H. Gross, On the Satake isomorphism, London Math. Soc. Lecture Note Ser. 254, Cambridge Univ. Press, 1998, 223--237 & Hecke eigenvalues and the Satake formula (Lemma 29.5) & Standard \\
\end{longtable}

\hypertarget{p-adic-hodge-theory-8-crys-1-and-crys-2}{%
\subsection{p-adic Hodge theory (§8; CRYS-1 and CRYS-2)}\label{p-adic-hodge-theory-8-crys-1-and-crys-2}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3171}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2927}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
J.-M. Fontaine, Le corps des périodes p-adiques; Représentations p-adiques semi-stables; Représentations \(ℓ\)-adiques potentiellement semi-stables, Astérisque 223 (1994), Exposés II, III and VIII & \(B_{\mathrm{st}}^{N=0} = B_{\mathrm{cris}}\); \(B_{\mathrm{cris}}^{G_L} = L_0\); \(\dim D_{\mathrm{cris}}(V) ≤ \dim V\), with equality exactly for crystalline \(V\); \(D_{\mathrm{pst}}\) and Weil--Deligne representations & Printed locators confirmed by both v36 readers (Grok chat and GPT bot): Exp. II §3.2.3, p. 82; Exp. III Prop. 5.1.2, p. 155, Prop. 1.4.2, p. 123, Déf. 1.5.1, p. 124, §5.1.4, p. 156; also 5.5.1--5.5.2, p. 165 (GPT bot) \\
P. Colmez, Théorie d\textquotesingle Iwasawa des représentations de de Rham d\textquotesingle un corps local, Ann. of Math. 148 (1998), 485--571 & \(A_{\mathrm{max}}\) and \(B_{\mathrm{max}}\) (Module 29, §11.1): §III.2, the definition of \(A_{\mathrm{max}}\); Lemme III.3.9, \(t/([ε] − 1)\) is a unit (locators as reported by GPT bot, author PDF pp. 24 and 29) & Standard \\
O. Brinon, Représentations cristallines dans le cas d\textquotesingle un corps résiduel imparfait, Ann. Inst. Fourier 56 (2006), 919--999 & \(D_{\mathrm{max}} = D_{\mathrm{cris}}\): Prop. 3.38, pp. 977--978; \(B_{\mathrm{max}} = B_{\mathrm{max}}^+[1/t]\): Notation 2.41, p. 947 (also read by Grok chat) & Read by GPT \\
J. Tate, p-divisible groups, in: \emph{Proc. Conf. Local Fields} (Driebergen, 1966), Springer, 1967, 158--183 & \(ℂ_ℓ(j)^{G_L} = 0\) for \(j ≠ 0\) (Lemma 29.20) & Standard \\
S. Bloch, K. Kato, L-functions and Tamagawa numbers of motives, in: \emph{The Grothendieck Festschrift I}, Progr. Math. 86, Birkhäuser, 1990, 333--400 & The rank of crystalline cocycles: Cor. 3.8.4 & As used in Modules 6 and 9 \\
B. Bhatt, M. Morrow, P. Scholze, Integral p-adic Hodge theory, Publ. Math. IHÉS 128 (2018), 219--397 & Generators of \(\ker θ\): Lemma 3.23 & As used in Modules 7--9 \\
O. Brinon, B. Conrad, \emph{CMI Summer School Notes on p-adic Hodge Theory}, 2009 & Admissible representations (§5.2) & Numbering not re-verified \\
J.-P. Serre, \emph{Local Fields}, Grad. Texts in Math. 67, Springer, 1979; \emph{Abelian \(ℓ\)-adic Representations and Elliptic Curves}, Benjamin, 1968 & Local fields and tame inertia (chs. I, IV); avatars of Hecke characters (chs. II--III) & Standard. Source REFERENCES: places confirmed \\
J. Ax, Zeros of polynomials over local fields --- the Galois action, J. Algebra 15 (1970), 417--428 & The frame layer (Module 8, §9) & As used in Module 8 \\
\end{longtable}

\hypertarget{the-weil-representation-theta-series-and-cm-57}{%
\subsection{The Weil representation, theta series and CM (§§5--7)}\label{the-weil-representation-theta-series-and-cm-57}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3171}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2927}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A. Weil, Sur certains groupes d\textquotesingle opérateurs unitaires, Acta Math. 111 (1964), 143--211; Sur la formule de Siegel dans la théorie des groupes classiques, Acta Math. 113 (1965), 1--87 & The Weil representation; convergence of theta integrals & As reported (C-04). Source REFERENCES: place confirmed \\
S. S. Kudla, Splitting metaplectic covers of dual reductive pairs, Israel J. Math. 87 (1994), 361--401; M. Harris, S. S. Kudla, W. J. Sweet, Theta dichotomy for unitary groups, J. Amer. Math. Soc. 9 (1996), 941--1004; C. Mœglin, M.-F. Vignéras, J.-L. Waldspurger, \emph{Correspondances de Howe sur un corps p-adique}, Lecture Notes in Math. 1291, Springer, 1987 & Models and splittings for unitary dual pairs & As reported (C-03). Source REFERENCES: HKS, place confirmed \\
A. Ichino, A regularized Siegel--Weil formula for unitary groups, Math. Z. 247 (2004), 241--277; S. Yamana, L-functions and theta correspondence for classical groups, Invent. Math. 196 (2014), 651--732; W. T. Gan, Y. Qiu, S. Takeda, The regularized Siegel--Weil formula (second term identity) and the Rallis inner product formula, Invent. Math. 198 (2014), 739--831 & Convergent Siegel--Weil for the pairs used (twist measures, \(z ≥ 2\)). v38: the task pack proves it (SW-02.63), so these are cross-references & As reported (C-04) \\
D. Mumford, On the equations defining abelian varieties I, Invent. Math. 1 (1966), 287--354; C. Birkenhake, H. Lange, \emph{Complex Abelian Varieties}, 2nd ed., Grundlehren Math. Wiss. 302, Springer, 2004 & Finite Heisenberg groups; theta functions with characteristics (§1, Prop. 3; ch. 6) & As reported in C-05, H1--H3 (accepted subitems only; the citation dossier was rejected because H4 remained incomplete) \\
V. Platonov, A. Rapinchuk, \emph{Algebraic Groups and Number Theory}, Academic Press, 1994; J. Tate, Fourier analysis in number fields and Hecke\textquotesingle s zeta-functions, in: J. W. S. Cassels, A. Fröhlich (eds.), \emph{Algebraic Number Theory}, Academic Press, 1967, 305--347 & Strong approximation (Thm 7.12); Tate\textquotesingle s thesis (Main Thm 4.4.1) & As reported (C-02) \\
K. Akin, D. A. Buchsbaum, J. Weyman, Schur functors and Schur complexes, Adv. Math. 44 (1982), 207--278 & The integral minor basis (Thm II.2.16, Prop. II.4.6) & As reported (C-02) \\
S. Chowla, A. Selberg, On Epstein\textquotesingle s zeta-function, J. Reine Angew. Math. 227 (1967), 86--110 & The CM period (leaf C12) & Closed by proof in the pack (Module 27A, §§27.9a--27.10a, v38); v39 states the exact hypotheses \\
Harish-Chandra, Discrete series for semisimple Lie groups II, Acta Math. 116 (1966), 1--111 & The formal degree (leaf C11) & Closed by proof in the pack (Module 27A, §§27.9a--27.10a, v38); v39 states the exact hypotheses \\
The Stacks Project, Tag 04GG & Commutative algebra in PATCH & Standard \\
\end{longtable}

\end{document}